\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=139mm,textheight=209mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{20,47,71}
\definecolor{sea}{RGB}{0,99,94}
\definecolor{clay}{RGB}{150,70,27}
\hypersetup{pdftitle={Projective rank and the greatest elements of quantum graph spectra},pdfauthor={},pdfsubject={Quantum graph colouring and zero-error information theory},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\qc}{\mathrm{qc}}
\newcommand{\me}{\mathrm{me}}
\newcommand{\xf}{\xi_f}
\newcommand{\xt}{\xi_{\tr}}

\newcommand{\calP}{\mathcal P}

\newcommand{\ab}{\operatorname{abl}}
\newcommand{\bx}{\boxtimes}
\newcommand{\op}{\operatorname}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doo}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Projective rank and the greatest elements of quantum graph spectra\par}
\end{center}
\begin{abstract}
For a graph on $N$ vertices we bound its quantum chromatic number by
\[
 1+2\lceil\log_2 N\rceil\,\lceil \xi_f(G)\log(2N)\rceil ,
\]
where $\xi_f$ is complex projective rank. We complete partial measurements recursively, separating the residual spaces of two halves of the vertex set by unitary conjugation. On disjunctive powers the quantum and entanglement-assisted chromatic numbers therefore have the same exponential rate, namely projective rank. Its value on the complement is the pointwise greatest element of both asymptotic spectra. Tracial rank gives the corresponding commuting theorem.

We give two further descriptions of the maximum, by exact return of a catalyst and by ordinary independence in a strong product priced by projective packing. For independent letters we determine the second-order cost of colouring an induced subgraph of prescribed probability and the exponential rate of the omitted mass above the entropy threshold. The variance is that of the negative logarithm of an optimal packing profile. Finally we identify quantum Shannon capacity with regularized projective packing. All measurement constructions are exact on their stated domains.
\end{abstract}

\clearpage
\tableofcontents
\clearpage

\section[Introduction]{Introduction and principal results}\label{intro}

A projective representation of a finite graph assigns a subspace of the same positive dimension to each vertex. Adjacent vertices receive orthogonal subspaces. A quantum colouring asks for more. At each vertex it requires a decomposition of the full ambient space into colour spaces, with orthogonality across every edge at each colour. The first problem has a continuous price, the ratio of ambient dimension to assigned dimension. The second has an integer price, the number of colours.

Can a good assignment of subspaces be completed at small cost? A tensor product gives many opportunities for success. One can measure successive copies until a vector falls in the assigned subspace. A difficulty remains even after arbitrarily many trials. A small residual space at each vertex can prevent exact completion. In a perfect colouring a single direction of failure matters.

We resolve this completion problem with a loss polynomial in the logarithm of the number of vertices. This has consequences even when all available near-optimal subspace assignments have enormous dimension. It also determines a largest spectral point in each of two graph preorders from quantum zero-error information theory.

\subsection{A finite estimate}

All graphs are finite, simple and undirected. Unless the empty graph is mentioned explicitly they are nonempty. Put $N=|V(G)|$. Logarithms without a base are natural. Write $\xf(G)$ for the infimum of $d/r$ over complex projective representations by rank-$r$ projections in dimension $d$. Let $\chi_q$, $\chi_{\me}$ and $\chi_*$ denote the chromatic costs for projective quantum, maximally entangled with general measurements, and entanglement-assisted homomorphisms, respectively. Section~\ref{models} gives the conventions.

\begin{theorem}[Completion]\label{t:completion}
Put $h_N=\lceil\log_2 N\rceil$. Then
\begin{align}
 \xf(G)&\le \chi_*(G)\le\chi_{\me}(G)\le\chi_q(G)
 \label{eq:chain}\\
 &\le 1+2h_N\ceil{\xf(G)\log(2N)}.\notag
\end{align}
For the commuting model the bounds are
\begin{equation}\label{eq:chainqc}
 \xt(G)\le\chi_{\qc}(G)
 \le 1+2h_N\ceil{\xt(G)\log(2N)},
\end{equation}
where $\xt$ is tracial rank. Neither statement assumes attainment of the rank infimum.
\end{theorem}

The bound is useful in a range where passing to independent sets and applying a classical covering estimate could lose a large factor. Nothing in the proof asks the vertex subspaces to commute. They need not be in generic position either.

\subsection{Powers, costs and spectra}

The disjunctive product $G\vee H$, also called the OR product, puts an edge between two pairs if at least one coordinate is adjacent. The strong product $G\bx H$ puts an edge between distinct pairs if the entries in each coordinate are equal or adjacent. These products are exchanged by complementation. Write $G^{\vee n}$ and $G^{\bx n}$ for their powers.

For an index $i$, the comparison $G\le_i H$ means there is a homomorphism of type $i$ from $\ov G$ to $\ov H$. A spectral point for this comparison is an order-preserving map to the nonnegative reals which takes disjoint unions to sums and strong products to products, takes $K_1$ to one and vanishes on the empty graph. These axioms are the part of the theory of asymptotic spectra needed here \cite{Strassen,Zuiddam,LZ}.

\begin{theorem}[Greatest spectral points]\label{t:max}
For $i\in\{q,\me,*\}$ one has
\[
 \lim_{n\to\infty}\chi_i(G^{\vee n})^{1/n}=\xf(G).
\]
The function $G\mapsto\xf(\ov G)$ is a spectral point for each of these comparisons and dominates every spectral point for that comparison. For $i=\qc$ both statements hold with $\xt$ in place of $\xf$.
\end{theorem}

The conclusion is simultaneous for all graphs. For every quantum spectral point $\phi$, every list of graphs $G_j$ and all nonnegative integers $n_j$,
\[
 \phi\left(\mathop{\boxtimes}_j G_j^{\bx n_j}\right)
 \le \prod_j \xf(\ov G_j)^{n_j},
\]
with equality for one and the same choice of $\phi$ for every list.

The orientation of the comparison is important. The chromatic cost of a graph in this order is the chromatic number of its \emph{complement}. Ordinary zero-error message transmission uses the opposite comparison, from an edgeless graph. The extremum describing capacity in the duality theorems of Zuiddam and Li--Zuiddam is a minimum \cite{Zuiddam,LZ}. A common maximum imposes no equality of minima.

\subsection{Operational versions}

Write $p(G)$ for the supremum of the sum of normalized ranks of projections on $G$ satisfying edge orthogonality, now with no common-rank condition. In particular zero projections are allowed. Write $aG$ for the disjoint union of $a$ copies of $G$.

\begin{theorem}[Catalysts and auxiliary graphs]\label{t:aux}
For positive integers $a,b$ and $i\in\{q,\me,*\}$ consider
\begin{equation}\label{eq:cat}
 (aG)\bx C\ \le_i\ (bK_1)\bx C
\end{equation}
with a nonempty graph $C$. The infimum of feasible $b/a$ is $\xf(\ov G)$. Every prescribed pair with strictly larger ratio is feasible.

For every graph parameter $u$ satisfying $\alpha\le u\le p$,
\begin{equation}\label{eq:price}
 \xf(\ov G)=\sup_H\frac{u(G\bx H)}{p(H)}.
\end{equation}
For relative error $\delta\in(0,1)$ the supremum can be approximated from below within a factor $1-\delta$ by replacing vertices of $\ov G$ by independent sets with at most $\lceil 2N^2/\delta\rceil$ vertices in total.
\end{theorem}

Here $\alpha$ denotes ordinary independence number. In particular one needs no quantum operation in the numerator of \eqref{eq:price}. The auxiliary graph is charged by a continuous packing parameter. Section~\ref{sec:codes} replaces that charge by the asymptotic growth of actual message counts on disjoint copies.

\subsection{A source with a permitted omitted set}

Suppose letters are sampled independently from a distribution $P$ on $V(G)$. We may omit a set of words of probability at most $\eps$. On the remaining induced subgraph of $G^{\vee n}$ we require an exact colouring. The omitted set is chosen before the strategy is used. This is different from allowing imperfect measurements on every word.

Let $\calP(G)$ be the closure of the vectors of normalized ranks of projective packings. For positive $P$ let $x$ minimize
\[
 H_{\calP}(G,P)=\min_{z\in\calP(G)}\sum_v P_v\log(1/z_v)
\]
and put $V_{\calP}(G,P)=\op{Var}_{v\sim P}(\log(1/x_v))$. For a law with zeros restrict to its support. Denote the minimum number of colours for this problem by $M_i(n,\eps)$.

\begin{theorem}[Source fluctuations]\label{t:source}
For fixed $0<\eps<1$ and $i\in\{q,\me,*\}$,
\begin{align*}
 \log M_i(n,\eps)
 &=n H_{\calP}(G,P)\\
 &\quad+\sqrt{n V_{\calP}(G,P)}\,\Phi^{-1}(1-\eps)
      +O_{G,P,\eps}(\log(2n)),
\end{align*}
where $\Phi$ is the standard normal distribution function. The commuting result uses the tracial packing corner. For rates strictly between this entropy and the maximum entropy on the support we give the exact omitted-mass exponent in Theorem~\ref{t:exponent}.
\end{theorem}

The proof identifies one random variable for both directions of the coding estimate. The supporting functional at the optimal profile tensorizes exactly. Applied to an arbitrary retained set it controls the upper tail of the sum of the logarithmic costs. This bypasses any need to choose continuous families of projectors depending on the empirical distribution.

\subsection{Codes}

Write $\alpha_q(G)$ for the number of projective quantum messages distinguishable in one use of the graph and $\Theta_q(G)$ for its strong-product capacity.

\begin{theorem}[Packing and transmission]\label{t:codes}
For every finite nonempty graph
\[
 \lim_{t\to\infty}\frac{\alpha_q(tG)}t=p(G),\qquad
 \Theta_q(G)=\lim_{n\to\infty}p(G^{\bx n})^{1/n}.
\]
For lexicographic powers $G^{[n]}$ there are positive constants depending only on $N$ such that for all $n\ge1$
\begin{align*}
 a_N p(G)^n &\le \alpha_q(G^{[n]})\le p(G)^n,\\
 \xf(G)^n &\le\chi_q(G^{[n]})\le b_N \xf(G)^n.
\end{align*}
\end{theorem}

There are two distinct uses of tensor slots in the proof. For colouring a single graph we look for a first successful slot. For transmission we assign several messages to a vertex and require different slots for the different messages. The latter construction takes account of the entire binomial distribution of successes.

\section[Prior work]{Prior work and distinctions}\label{sec:prior}

\subsection{Which product is being coloured?}

Shannon's zero-error problem leads to a strong product of confusability graphs \cite{Shannon}. Two words are confusable when their coordinates are pairwise confusable. Lov\'asz's theta function gives a multiplicative upper bound on the resulting independence problem \cite{Lovasz}. The use of a chromatic number in a problem with side information likewise requires care about which words must be separated \cite{Wits,BBLPS,Stahlke}.

In this paper a source word is in conflict with another as soon as \emph{one} coordinate is in conflict. The other letters may be arbitrary. For instance let $G$ be the path $0,1,2$. The words $(0,0)$ and $(2,1)$ are adjacent in the disjunctive square but not in the strong square. In the lexicographic square their first unequal letters decide against adjacency. Reversing both words makes them adjacent in the lexicographic square. Thus even the order of coordinates must be respected in parts of the proof.

The asymptotic cost computed here is the rank in the graph semiring with the cohomomorphism order, after complementation of the input. We make no claim that colouring strong powers of the input itself gives the same answer.

\subsection{Known rank inequalities}

Quantum graph colourings can be described by perfect strategies for a two-player game \cite{CHTW,Cameron}. The theory of quantum homomorphisms developed by Man\v cinska and Roberson \cite{MR} makes the corresponding composition laws transparent. Projective rank is an established lower bound for quantum colouring. Cubitt et al.\ \cite{Cubitt} treat related homomorphism monotones and products. Paulsen et al.\ \cite{PSS} introduce tracial rank, give its connection with traces on operator algebras and treat its multiplicativity. We include the dimension arguments because their versions with a fixed dimension bound and with different vertex demands will also be used.

Li and Zuiddam \cite{LZ} prove that complement projective rank belongs to the quantum spectrum. Li \cite[Lemma 2.6(e)]{Li} records membership for the assisted order. We give the support-rank argument directly in Section~\ref{models}. The question addressed by Theorem~\ref{t:max} is whether any spectral point can be larger, even on one graph. What is needed is a rounding inequality in the other direction. It has to hold without a factor depending on the representation dimension.

For comparison, the ordinary fractional chromatic number is the asymptotic chromatic cost for OR powers. A simple randomized covering proof loses only a logarithmic factor in the number of vertices \cite{LovCover,SU}. A classical independent set covers all of its own vertices simultaneously. The normalized ranks of a quantum packing need not arise as marginal inclusion probabilities of a random independent set. A proof using that interpretation would assume precisely the classicality that a quantum representation can avoid.

\subsection{Graph entropy}

K\"orner's graph entropy \cite{Korner} concerns high-probability induced subgraphs of disjunctive powers. Convex corners, their antiblockers and the associated entropy functions were studied by Fulkerson \cite{Fulkerson} and by Csisz\'ar, K\"orner, Lov\'asz, Marton and Simonyi \cite{CKLMS}. Our use of a supporting vector and the entropy decomposition belongs to that theory. We give proofs in the specific setting to identify the sets of feasible profiles on which these arguments operate.

Vrana \cite{Vrana} defines the probabilistic refinement of a spectral point using type classes and associates a convex corner with it. Tasn\'adi and Vrana \cite{TV} study an asymptotic equipartition property for graph parameters, including Markov sources. In our setting the corner can be read directly from the projection traces. We prove inequalities for arbitrary retained sets, including those which cut through a type class. The resulting normal approximation concerns the actual integer colouring problem in each model. Its proof uses a one-dimensional normal estimate as in finite-blocklength source coding \cite{KV}. The exponent argument also uses the method of types \cite{Csiszar}.

\subsection{Two forms of assistance}

Returning a graph factor unchanged in a comparison and paying for an auxiliary graph by a numerical invariant are two different operations. The first is related to the direct-sum construction for catalytic conversion \cite{Duan,LL}. The second has a classical counterpart in relative fractional independence \cite{Ratio} and a quantum motivation in \cite[Definition 4.2]{Li}. In our formula the denominator is precisely the packing number. Changing it can change the answer.

We work over complex Hilbert spaces. All principal theorems are independent of the separation examples of \cite{Li} and of the computability theorems of \cite{Ganz}. The latter enter only the example after Proposition~\ref{p:fail} and the applications explicitly invoking them in Section~\ref{dimension}. No separation of the minima of two spectra is used to identify their greatest points.

\section[Models]{Measurements, homomorphisms and ranks}\label{models}

\subsection{Four conventions}

Write $v\sim w$ for adjacency and $v\simeq w$ for equality or adjacency. Nonadjacency $v\not\sim w$ includes equality. For a map from $G$ to $H$, the forbidden pairs of inputs and outputs are
\[
                  v\sim w,\qquad x\not\sim y .
\]
A projective measurement is a finite family of self-adjoint projections with sum the identity. Zero entries are allowed. Pairwise orthogonality follows from the sum condition. Indeed, compressing the sum by one projection $P$ leaves a sum of positive terms $PQP$ equal to zero over the other entries. Each $QP$ therefore vanishes.

\begin{definition}\label{d:models}
Write $G\to_i H$ for the existence of one of the following arrays indexed by $v\in V(G)$ and $x\in V(H)$. In every case
\begin{equation}\label{zero}
                 E_{vx}E_{wy}=0
       \quad\text{on all forbidden pairs}.
\end{equation}
\begin{enumerate}
\item For $i=q$ the entries are complex matrices in a common positive dimension, with each row a projective measurement.
\item For $i=*$ the entries are positive semidefinite matrices with
\[
             \sum_x E_{vx}=\rho,\quad \Tr\rho=1
\]
for the same matrix $\rho$ at every vertex. By restricting to the support take $\rho$ positive definite.
\item For $i=\me$ impose in addition $\rho=I/k$ in dimension $k$.
\item For $i=\qc$ the rows are projective measurements in a finite von Neumann algebra with a faithful normal tracial state.
\end{enumerate}
Define $\chi_i(G)=\min\{c:G\to_i K_c\}$. Set $G\le_i H$ when $\ov G\to_i\ov H$.
\end{definition}

The commuting convention is the synchronous tracial one \cite{PSS}. A tracial state on a unital $C^*$-algebra can be passed to its tracial GNS von Neumann algebra. For clarity, in the representation on the Hilbert space of square-integrable elements, right multiplication commutes with left multiplication and has a cyclic vector given by the identity. This vector is therefore separating for the left von Neumann algebra. Its vector state is faithful, normal and tracial, the last assertion by bounded strong approximation. We will also use this argument for moment limits.

For the assisted interpretation, let $\rho$ be diagonal in a chosen basis. A purification is $\sum_a\sqrt{\rho_{aa}}\,e_a\otimes e_a$. The positive operators
\[
                  (\rho^{-1/2} E_{vx}\rho^{-1/2})^{\mathsf T}
\]
sum to the identity over $x$ for each $v$. Measuring the first factor gives unnormalized conditional states $E_{vx}$ on the second. Perfect distinguishability of two such states is orthogonality of their supports, equivalently the product condition. This explains why the generalized measurement model does not impose orthogonality within a row. Conversely the sum of the conditional states is the reduced density matrix, independent of the measurement choice. For these zero-error formulations see \cite{BBLPS,Cubitt}.

\begin{lemma}[Composition]\label{compose}
For each convention, homomorphisms compose. Ordinary homomorphisms give homomorphisms in all four conventions. A projective quantum homomorphism gives both a maximally entangled homomorphism and a commuting homomorphism.
\end{lemma}
\begin{proof}
For arrays $E:G\to_i H$ and $F:H\to_i J$ take
\[
               A_{vz}=\sum_x E_{vx}\otimes F_{xz}.
\]
The row sums are tensor products of row sums. In the projective cases the terms in a fixed entry are orthogonal for different $x$, so the entries are projections. In the tracial case use the spatial tensor product and the product trace. In the assisted cases the sums are positive and the new density is the product density.

If $v\sim w$ and $z\not\sim z'$, the term indexed by $x,y$ in $A_{vz}A_{wz'}$ vanishes in its first factor when $x\not\sim y$ and in its second factor otherwise. Ordinary homomorphisms use point masses in dimension one. For the maximally entangled convention divide every entry of a projective matrix strategy by its dimension. Matrices with normalized trace give the last assertion.
\end{proof}

\subsection{Trace normalization}

A packing on $G$ in a tracial algebra $(M,\tau)$ is a family of projections $P_v$ with $P_vP_w=0$ on edges. In matrices always take $\tau=\Tr/d$. Write
\begin{align}
 \xi(G)&=\inf_P\frac{1}{\min_v\tau(P_v)},\label{eq:xi}\\
 p_{\mathsf m}(G)&=\sup_P\sum_v\tau(P_v).
\end{align}
In \eqref{eq:xi} a zero minimum costs infinity. The subscript $\mathsf m$ designates either the matrix setting $f$ or the tracial setting $\tr$. We suppress it on $\xi$ when both proofs apply. Thus $p_f=p$. In matrices trimming every range to the smallest rank preserves the edge products. This proves agreement of \eqref{eq:xi} with the common-rank convention. For a nonempty graph,
\[
       1\le\xt(G)\le\xf(G)\le N,\qquad
       1\le p(G)\le p_{\tr}(G)\le N.
\]
For the last upper bound on $\xf$ use distinct coordinate lines. For the first lower bound on packing put the identity at one vertex and zeros elsewhere. We assign both rank and packing value zero at the empty graph, separately from the reciprocal formula.

For a nonzero projection $S$, its corner $SMS$ has unit $S$ and normalized trace $\tau_S(A)=\tau(A)/\tau(S)$. In a matrix algebra it acts on the range of $S$. We use the following consequence whenever a family of projections has a common upper bound $S$:
\begin{equation}\label{eq:corner}
 \min_v\tau(P_v)\ge t,\quad P_v\le S
 \quad\Longrightarrow\quad \tau(S)\ge t\,\xi(G).
\end{equation}
For $t>0$ this follows by using the family in the corner, and for $t=0$ the assertion is automatic.

\subsection{Monotonicity with a nonscalar reduced state}

\begin{proposition}\label{p:mono}
If $G\to_* H$ then $\xf(G)\le\xf(H)$. If $G\to_{\qc}H$ then $\xt(G)\le\xt(H)$.
\end{proposition}
\begin{proof}
Take an assisted array in dimension $k$ and projections $Q_x$ representing $H$ in dimension $d$ at common rank $r$. Set
\[
                  B_v=\sum_x E_{vx}\otimes Q_x.
\]
For adjacent $v,w$, all terms of $B_vB_w$ vanish. When $x\sim y$ use $Q_xQ_y=0$, and otherwise use \eqref{zero}. The supports of the positive $B_v$ therefore pack $G$.

To estimate their ranks let
\[
                  A_v=(\rho^{-1/2}\otimes I)B_v
                              (\rho^{-1/2}\otimes I).
\]
Since $0\le B_v\le\rho\otimes I$, the matrix $A_v$ is a positive contraction. Its ordinary trace is
\[
 \Tr A_v=r\sum_x\Tr(\rho^{-1/2}E_{vx}\rho^{-1/2})=rk .
\]
Consequently $\rk B_v=\rk A_v\ge rk$. Applied to the original supports in dimension $kd$, this gives ratio at most $d/r$. Taking infima proves the matrix statement.

In the commuting case use a packing $Q_x$ with minimum trace $t$. Now $\sum_x E_{vx}\otimes Q_x$ is itself a projection, by row orthogonality, and has trace at least $t$. The zero products hold as before.
\end{proof}

Congruence by $\rho^{-1/2}$ need not preserve the orthogonality used in the first paragraph. It is applied solely to compute a lower bound on rank. This distinction is essential for the assisted model.

On a complete graph the projections are mutually orthogonal, so both ranks equal its order. Proposition~\ref{p:mono} and Lemma~\ref{compose} give all the lower bounds and model comparisons in Theorem~\ref{t:completion}.

\section[Completion]{Completing a family of partial measurements}\label{sec:round}

We first give the argument in matrices. The tracial extension requires one additional point about the centre of the algebra. Throughout this section the projectors at different vertices need not commute.

\subsection{The first successful slot}

Suppose $P_v$ pack $G$ in dimension $d$, with minimum normalized rank $t>0$. Use $\ell$ tensor slots. Let $P_{vj}$ be $P_v$ acting in slot $j$, with the identity in other slots. For each vertex put
\begin{align}
 A_{vj}&=\left(\prod_{k<j}(I-P_{vk})\right)P_{vj},
         \qquad 1\le j\le\ell,\label{eq:first}\\
 R_v&=\prod_{k=1}^{\ell}(I-P_{vk}).
\end{align}

\begin{lemma}\label{l:resid}
At each vertex the entries $A_{v1},\ldots,A_{v\ell},R_v$ form a projective measurement. Along edges $vw$ one has $A_{vj}A_{wj}=0$ for every $j$. If $S$ is the projection onto the span of the residual ranges, then
\begin{equation}\label{eq:res}
                 \tau(S)\le N(1-t)^\ell.
\end{equation}
\end{lemma}
\begin{proof}
The projections for a fixed vertex act in separate slots. The summands in \eqref{eq:first} are successive differences of the decreasing products of the failure projections. Their sum is $I-R_v$. The inclusions $A_{vj}\le P_{vj}$ and $A_{wj}\le P_{wj}$ imply the edge rule. In detail,
\[
 A_{vj}A_{wj}=A_{vj}P_{vj}P_{wj}A_{wj}=0 .
\]
Tensor independence of the normalized trace gives $\tau(R_v)=(1-\tau(P_v))^\ell$. Subadditivity of the dimension of a sum of subspaces proves \eqref{eq:res}.
\end{proof}

Merely using $R_v$ as a final colour would generally fail. If $P_v,P_w$ are distinct coordinate lines in dimension three, their orthogonal complements meet in a line. In $\ell$ slots the tensor power of that line is still in both residual ranges. The estimate \eqref{eq:res} is useful because it controls all residuals at once.

\subsection{Two halves}

Let $V_0,V_1$ partition the vertex set. Assume the right side of \eqref{eq:res} is at most $1/2$. There exist unitaries $U_0,U_1$ with
\[
               (U_0 S U_0^*)(U_1 S U_1^*)=0 .
\]
Indeed take $U_0=I$ and extend an isometry from $\op{ran} S$ to a subspace of its orthogonal complement to a unitary. Conjugate each measurement in $V_b$ by $U_b$. Common conjugation in a part preserves its internal edge products. Products of first-success projections across parts are no longer controlled. We give them disjoint palettes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \j in {0,1}{
 \draw[ink!60] (0,-1.35*\j) rectangle (9,-1.35*\j+.8);
 \node[left] at (-.1,-1.35*\j+.4) {$V_{\j}$};
}
\fill[sea!20] (.02,.02) rectangle (2.98,.78);
\fill[sea!20] (3.02,-1.33) rectangle (5.98,-.57);
\foreach \j in {0,1}{
 \fill[clay!16] (6.02,-1.35*\j+.02) rectangle (8.98,-1.35*\j+.78);
 \draw[ink!60] (3,-1.35*\j) -- +(0,.8);
 \draw[ink!60] (6,-1.35*\j) -- +(0,.8);
}
\node at (1.5,.4) {$U_0 A_{vj} U_0^*$};
\node at (4.5,.4) {$0$};
\node at (1.5,-.95) {$0$};
\node at (4.5,-.95) {$U_1 A_{vj} U_1^*$};
\node at (7.5,.4) {$R'_v\otimes D^0_{vc}$};
\node at (7.5,-.95) {$R'_v\otimes D^1_{vc}$};
\node[sea] at (1.5,1.22) {$\ell$ colours};
\node[sea] at (4.5,1.22) {$\ell$ colours};
\node[clay] at (7.5,1.22) {shared colours};
\draw[clay,thick,{Latex}-{Latex}] (7.5,-.04)--(7.5,-.51);
\node[clay] at (7.5,-1.8) {orthogonal supports};
\end{tikzpicture}
\caption{A row for a vertex in each half. Identities in the first two columns are suppressed. The last column uses the same colour labels on both sides of the cut.}
\label{fig:halves}
\end{figure}

\begin{lemma}[Completion on a cut]\label{l:cut}
Suppose each induced graph $G|_{V_b}$ has a projective colouring with at most $c$ colours on the same Hilbert space $K$. Under the preceding hypotheses $G$ has a projective colouring with $2\ell+c$ colours on $(\C^d)^{\otimes\ell}\otimes K$.
\end{lemma}
\begin{proof}
Append zero entries as necessary and denote the two colourings by $D^b_{vc'}$, $1\le c'\le c$. For $v\in V_b$ write $R'_v=U_bR_vU_b^*$. Assign entries
\begin{align*}
 E_{v,(a,j)}&=\one_{\{a=b\}}\,U_b A_{vj}U_b^*\otimes I_K,\\
 E_{v,c'}&=R'_v\otimes D^b_{vc'} .
\end{align*}
Here the labels $c'$ are disjoint from the pairs $(a,j)$. The row sum is $(I-R'_v)\otimes I_K+R'_v\otimes I_K$. Every entry is a projection. For an internal edge the first colours obey the edge rule by Lemma~\ref{l:resid}, and the last colours obey it by the smaller colouring. For a crossing edge at least one first entry at each label is zero. The two last entries have orthogonal first factors, regardless of the second factors.
\end{proof}

The use of a common $K$ costs nothing if only colour counts matter. Two unrelated colourings on $K_0,K_1$ can both be used in $K_0\otimes K_1$. A sharper dimension estimate is available because the recursion can use a fixed format.

\begin{proposition}[Explicit dimension]\label{p:dimension}
With the above packing, suppose $\ell\ge1$ and
\[
                      N(1-t)^\ell\le\tfrac12 .
\]
There is a quantum colouring using at most $1+2h_N\ell$ colours and dimension $d^{h_N\ell}$.
\end{proposition}
\begin{proof}
For each $k$ from zero to $h_N$, colour every nonempty induced subgraph of size at most $2^k$ using at most $1+2k\ell$ colours in dimension $d^{k\ell}$. At $k=0$ the scalar identity is enough. At a later step a singleton can use the identity in the required dimension. Split any larger set into two nonempty parts differing in size by at most one. Both have size at most $2^{k-1}$. The residual-span estimate holds on the restricted family since the original $t,N$ still work. By induction the two child colourings are available on the same space of dimension $d^{(k-1)\ell}$. Apply Lemma~\ref{l:cut}. This adds exactly $\ell$ slots along any path through the recursion, independently of the number of nodes.
\end{proof}

\begin{proof}[Proof of the matrix upper bound in Theorem~\ref{t:completion}]
Set $\ell=\ceil{\xf(G)\log(2N)}$ and $t_0=1/\xf(G)$. Since $t_0>0$,
\[
                N(1-t_0)^\ell<N e^{-t_0\ell}\le\tfrac12 .
\]
The strict inequality provides an interval below $t_0$ on which Proposition~\ref{p:dimension} applies. By the definition of the supremal minimum trace there is a packing in this interval or at $t_0$. The integer $\ell$ was chosen before approximating the rank. This proves the asserted ceiling even when $\xf(G)\log(2N)$ is an integer.
\end{proof}

\subsection{A variable-depth estimate}

A partition into halves minimizes depth but may fail to exploit colourable subgraphs. The same proof permits a different division at every node.

\begin{proposition}\label{p:tree}
Consider a rooted binary tree of nonempty vertex sets, with root $V(G)$ and two children partitioning each internal node $W$. Each leaf $L$ has a quantum colouring with $c_L$ colours. At an internal node $W$ choose any packing on the induced subgraph with traces $t_v$ and a positive integer $\ell_W$ for which
\[
                \sum_{v\in W}(1-t_v)^{\ell_W}\le\tfrac12.
\]
Then
\[
       \chi_q(G)\le\max_L\left(c_L+
                           2\sum_{W\text{ strictly above }L}\ell_W\right).
\]
\end{proposition}
\begin{proof}
At a vertex set $W$ the proof of Lemma~\ref{l:resid} bounds the trace of the span by the indicated sum before replacing all traces by their minimum. Combine the two child spaces by tensor product if necessary. Lemma~\ref{l:cut} bounds the cost by twice the local length plus the greater child cost. Iteration gives the path maximum.
\end{proof}

For instance partition into $s$ independent sets first and build a balanced binary tree on these sets. One obtains $1+2\lceil\log_2 s\rceil\ell$ with the original choice of $\ell$. More generally the local tests can use a packing adapted to the distribution of the hard vertices rather than one packing for the full graph.

\section[Tracial completion]{Moving residual projections in a finite factor}\label{sec:factor}

In the commuting model the orthogonal sum of two equivalent copies of a projection need not fit inside the unit merely because its scalar trace is at most one half. In $\C\oplus\C$ with equal trace weights, $(1,0)$ is central and cannot be moved by a unitary. We explain why no condition on the centre has to appear in Theorem~\ref{t:completion}.

\subsection{A factor containing the given algebra}

We use the standard tracial tensor and crossed product constructions \cite{Takesaki,Popa}. Here is an explicit choice which also works for atomic algebras.

\begin{lemma}\label{l:factor}
Any von Neumann algebra $M$ with faithful normal tracial state embeds unitally and trace-preservingly in a finite factor.
\end{lemma}
\begin{proof}
Form the bilateral tensor product
\[
 D=\overline{\bigotimes}_{j\in\Z}
                    (M\ \overline\otimes\ M_2(\C))
\]
with the product trace and let $\sigma$ shift the factors by one. This algebra is the weak closure in the tracial representation of the union of the finite tensor products. Their union is dense in $L^2(D)$. Embed $M$ in slot zero. Form $B=D\rtimes_\sigma\Z$ with implementing unitary $u$, so $uau^*=\sigma(a)$.

In the regular tracial representation, the trace of a finite sum $\sum_j a_j u^j$ is $\tau_D(a_0)$. The terms of distinct indices are orthogonal in the associated $2$-norm. Indeed the coefficient at zero in the product of the adjoint of a sum with itself has trace $\sum_j\tau_D(a_j^*a_j)$. Invariance of the trace under $\sigma$ gives traciality by computing the constant coefficients of two products in opposite orders. Completing in the regular representation gives a faithful normal tracial state and the orthogonal decomposition
\[
                    L^2(B)=\bigoplus_j L^2(D)u^j.
\]
For a bounded element the coefficient $a_j$ is the trace-preserving conditional expectation onto $D$ of its product on the right by $u^{-j}$. Equivalently the constant coefficient is compression to the zeroth summand.

If the element is central, comparison of its coefficients after multiplication by $x\in D$ gives
\[
                         x a_j=a_j\sigma^j(x).
\]
Fix $j\ne0$ and approximate $a_j$ by a local tensor sum $c$ in $2$-norm. Choose a trace-zero self-adjoint unitary $x$ in a matrix slot with that slot and its $j$-translate outside the support of $c$. By product trace,
\[
 \sqrt{2}\,\|c\|_2=\|xc-c\sigma^j(x)\|_2\le 2\|c-a_j\|_2 .
\]
Letting the error tend to zero proves $a_j=0$. Commutation with $u$ implies $\sigma(a_0)=a_0$. For local elements $x,y$ one has $\tau_D(x\sigma^m(y))=\tau_D(x)\tau_D(y)$ for all sufficiently large $m$. Approximation and Cauchy--Schwarz give convergence to the same product for arbitrary $L^2$ elements. Apply this to $a_0^*,a_0$ to see that $\|a_0\|_2^2=|\tau_D(a_0)|^2$. Thus $a_0$ is scalar.
\end{proof}

\subsection{Trace and dimension}

In a finite von Neumann algebra projections have joins, given by closed spans of ranges. For two projections $P,Q$ the polar decomposition of $(1-P)Q$ identifies $Q-(P\wedge Q)$ with $(P\vee Q)-P$ by a partial isometry. To see the final support, project the dense sum of the ranges onto the orthogonal complement of $P$. Its closure there is the desired difference. Equality of the traces of the two support projections gives
\[
            \tau(P\vee Q)+\tau(P\wedge Q)=\tau(P)+\tau(Q).
\]
In particular the finite subadditivity required in Lemma~\ref{l:resid} still holds.

In a finite factor two projections of equal trace are unitarily conjugate, and a projection of smaller trace is equivalent to a subprojection of the larger \cite{Takesaki,Popa}. One proof uses a maximal orthogonal family of partial isometries matching subprojections of the two projections. If both remainders were nonzero, the corner between them would be nonzero since their central supports are one. Polar decomposition would extend the family. Trace decides which remainder vanishes. At equal trace also match the complementary projections to obtain a unitary. Applied to $S$ and $1-S$, this gives the unitary required at the cut.

\begin{proof}[Completion of Theorem~\ref{t:completion}]
Use tracial tensor powers and the products \eqref{eq:first}. Take the join of the residuals and embed the tensor algebra trace-preservingly in a factor by Lemma~\ref{l:factor}. Subadditivity gives the same trace bound. The preceding comparison gives the two orthogonal images. For child strategies take spatial tensor products and pad by identities. The proof of Lemma~\ref{l:cut} takes place inside that finite tracial tensor product. Iterating through the balanced tree and using the same strict slack at $1/\xt(G)$ proves \eqref{eq:chainqc}.
\end{proof}

No matrix approximation of a general tracial algebra has been used. In the finite-dimensional proof all conjugations took place inside matrices of the stated size.

\section[Products and spectra]{Products and spectral maxima}\label{sec:products}

\subsection{Substituting an entire graph at a vertex}

The join $G*H$ is obtained from disjoint union by making every vertex of the first graph adjacent to every vertex of the second. In a substitution $G[H_v:v\in V(G)]$ the fibre over $v$ is $H_v$. Distinct fibres are completely joined if their indices are adjacent, and otherwise no edge joins them. The special case $H_v=H$ is the lexicographic product $G[H]$. For a set $S$ of vertices we use $G|_S$ to denote the induced subgraph, to avoid confusion with substitution.

\begin{lemma}\label{l:products}
For either rank in \eqref{eq:xi},
\begin{align}
 \xi(G*H)&=\xi(G)+\xi(H),\label{eq:join}\\
 \xi(G[H])&=\xi(G\vee H)=\xi(G)\xi(H).\label{eq:mul}
\end{align}
Also $p_{\mathsf m}(G[H])=p_{\mathsf m}(G)p_{\mathsf m}(H)$ in both models.
\end{lemma}

\begin{proof}
In the join take the two span projections of a packing with minimum trace $t>0$. They are orthogonal. Applying \eqref{eq:corner} to each gives $1\ge t(\xi(G)+\xi(H))$. Conversely choose packings of costs $u,v$ and form a direct sum giving their summands trace weights $u/(u+v)$ and $v/(u+v)$. Each vertex now receives trace at least $1/(u+v)$. In matrices approximate these weights by taking sufficiently many copies of the two spaces. For dimensions $d,e$ the weights $ad/(ad+be)$ with positive integers $a,b$ are dense in $[0,1]$. Pass to the limit and then infimize in $u,v$.

For both products in \eqref{eq:mul}, tensoring the vertex projections gives the upper bound. Any packing $R_{vx}$ in the lexicographic product yields span projections
\[
                       S_v=\bigvee_{x\in V(H)} R_{vx}
\]
which pack $G$. The trace of each is at least $t\xi(H)$ by \eqref{eq:corner} when all entries have trace at least $t$. This gives the reverse rank inequality. The OR product contains all the lexicographic edges, so its lower bound follows as well.

For the packing assertion allow zero $S_v$. In each nonzero corner the sum of the normalized traces is at most $p_{\mathsf m}(H)$. Thus
\[
              \sum_{v,x}\tau(R_{vx})\le
                   p_{\mathsf m}(H)\sum_v\tau(S_v)
                 \le p_{\mathsf m}(H)p_{\mathsf m}(G).
\]
The reverse inequality again follows by tensoring approximate optimizers.
\end{proof}

The proof for packing also works for the OR product, by the same edge inclusion and tensor construction. This does not imply multiplicativity of packing for strong products. Section~\ref{sec:price} identifies instead the largest possible multiplicative amplification relative to the price of the other factor.

\subsection{The rate sandwich}

For $M\ge1$ define
\[
              L(M)=1+2\ceil{\log_2 M}\big(\log(2M)+1\big).
\]
For a colouring model $i$ set $\xi_i=\xf$ for $i=q,\me,*$ and $\xi_{\qc}=\xt$. These subscripts on rank are a convention for the rest of the paper. By $\xi_i\ge1$ and Theorem~\ref{t:completion},
\begin{equation}\label{eq:sandwich}
            \xi_i(F)\le\chi_i(F)\le L(|V(F)|)\xi_i(F).
\end{equation}
For a mixed product $F=G_1\vee\cdots\vee G_n$ put $m_j=|V(G_j)|$. Then
\begin{equation}\label{eq:mixed}
 0\le\log\chi_i(F)-\sum_j\log\xi_i(G_j)
       \le\log L\left(\prod_j m_j\right).
\end{equation}
The upper error is $O(\log(2+\sum_j\log m_j))$, with an absolute constant. This estimate applies to a sequence of nonidentical graphs without any compactness or convergence hypothesis on the optimal representations.

\begin{proof}[Proof of Theorem~\ref{t:max}]
Take $G_j=G$ in \eqref{eq:mixed} and divide by $n$. The upper error vanishes. To prove spectral membership put $s_i(G)=\xi_i(\ov G)$. Complementing disjoint union gives join, and complementing strong product gives OR. Lemma~\ref{l:products} proves the two semiring identities. The comparison direction follows from Proposition~\ref{p:mono}. The zero and unit values are immediate.

Now let $\phi$ be any spectral point for the same comparison. For every $n$ there is an inequality
\[
            G^{\bx n}\le_i c_n K_1,\qquad
            c_n=\chi_i((\ov G)^{\vee n}).
\]
Consequently $\phi(G)^n\le c_n$. Take nth roots and use the first part on $\ov G$. This proves $\phi(G)\le s_i(G)$.
\end{proof}

In particular the maximum is obtained without the existence part of a spectral duality theorem. The explicit upper bound on a finite colouring is doing the work. Conversely, using only that $\xf(\ov G)$ is a spectral point would have given the lower bound in this argument.

\subsection{Uniformity and a finite comparison consequence}

\begin{corollary}\label{c:sep}
For every graph $F$,
\[
            1\le\frac{\chi_q(F)}{\chi_*(F)}\le L(|V(F)|).
\]
For every pair of nonempty graphs $G,H$ with $G\to_*H$, one has
\[
         \chi_q(G^{\vee n})\le L(|V(G)|^n)\chi_q(H^{\vee n}).
\]
\end{corollary}
\begin{proof}
The first statement follows by \eqref{eq:sandwich}. In the second use Proposition~\ref{p:mono} to compare the two bases $\xf(G),\xf(H)$ before applying \eqref{eq:mixed}.
\end{proof}

One must be careful about the meaning of the last inequality. The conclusion concerns the scalar cost of a colouring. It supplies no replacement for an assisted homomorphism with an arbitrary noncomplete target at the same block length.

\begin{example}[Rounding costs on perfect graphs]
If a graph has $\omega(G)=\chi(G)=s$, then every parameter in \eqref{eq:chain} equals $s$ and both parameters in \eqref{eq:chainqc} equal $s$. Restricting to a clique gives the lower bound and a classical colouring the upper bound. The same equality holds at $s^n$ on OR powers, by taking the product of the clique and the product of the colourings. Even when $s>1$ the general loss factor can thus be absent at every length.
\end{example}

\section[Catalysts]{Exact return of a graph factor}\label{sec:catalyst}

\subsection{Comparison operations}

The following elementary compatibility facts permit us to pass from large powers to a single comparison. We include the measurement details because one common density matrix must work on every row in the assisted model.

\begin{lemma}\label{l:semiring}
If $G\le_i H$ and $A\le_i B$, then
\[
           G+A\le_i H+B,\qquad G\bx A\le_i H\bx B .
\]
Here $+$ denotes disjoint union. The conclusions apply to every model of Definition~\ref{d:models}.
\end{lemma}
\begin{proof}
In complements the first assertion is compatibility of homomorphisms with join. In the projective cases use the first strategy on the first part tensored with an identity on the second space, and the second strategy with an identity on the first space on the other part. Pad by zeros on the opposite part. Cross edges always go to cross edges. In the two assisted cases use the unused density matrix instead of the unused identity, so the row sum on both parts equals $\rho_1\otimes\rho_2$.

For the second assertion use $E_{vx}\otimes F_{wy}$ with inputs $(v,w)$ and outputs $(x,y)$. A conflict for the OR product in the domain contains an adjacent coordinate. Both target coordinates must be nonadjacent for the output to be forbidden. Hence the corresponding factor vanishes. The tensor row sums have the required form in each setting.
\end{proof}

\subsection{A telescoping sum of products}

\begin{lemma}\label{l:cat}
Suppose $X^{\bx n}\le_i Y^{\bx n}$ for some $n\ge1$. There is a graph $C$ with $X\bx C\le_i Y\bx C$ and
\[
            |V(C)|\le n\max(|V(X)|,|V(Y)|)^{n-1}.
\]
\end{lemma}
\begin{proof}
Set $G^{\bx0}=K_1$ and take
\begin{equation}\label{eq:telescoping}
           C=\sum_{j=0}^{n-1} X^{\bx j}\bx Y^{\bx(n-1-j)}.
\end{equation}
Strong product distributes over disjoint union. The intermediate mixed powers on both sides are isomorphic. Use the given comparison on the unmatched pair and identities on all other summands. Lemma~\ref{l:semiring} proves the result and summing the orders gives the bound.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.32cm,y=1.4cm,>=Latex,font=\small]
\node[ink] at (-.65,1) {$X C$};
\node[ink] at (-.65,0) {$Y C$};
\foreach \j/\lab in {0/X^4,1/X^3Y,2/X^2Y^2,3/XY^3}{
\node[draw=sea,rounded corners,minimum width=1.55cm,minimum height=.7cm] (a\j) at (\j,1) {$\lab$};}
\foreach \j/\lab in {0/Y^4,1/X^3Y,2/X^2Y^2,3/XY^3}{
\node[draw=sea,rounded corners,minimum width=1.55cm,minimum height=.7cm] (b\j) at (\j,0) {$\lab$};}
\draw[->,thick,clay] (a0)--(b0);
\foreach \j in {1,2,3}{\draw[->,sea] (a\j)--node[right]{id} (b\j);}
\end{tikzpicture}
\caption{For $n=4$ the summands can be reordered to leave just one comparison. Juxtaposition denotes strong product. The disjoint union of the degree-three mixed products is returned exactly.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{t:aux}, catalytic part]
Every nonempty $C$ has $s_i(C)\ge1$. Apply the greatest point to \eqref{eq:cat} and cancel this positive real number. This gives $a\,s_i(G)\le b$.

Conversely put $X=aG$, $Y=bK_1$ and assume $a\,s_i(G)<b$. Since $s_i(X)=a\,s_i(G)$ and $Y^{\bx n}$ is edgeless on $b^n$ vertices, Theorem~\ref{t:max} gives $X^{\bx n}\le_i Y^{\bx n}$ for some $n$. Apply Lemma~\ref{l:cat}. Positive rationals strictly above $s_i(G)$ approach it arbitrarily closely.
\end{proof}

The proof also applies to the commuting model with $s_{\qc}(G)=\xt(\ov G)$. In the finite-dimensional cases one may use a quantum comparison for the sufficient direction simultaneously for all three models. Given a finite list of strict comparisons for one model, form the product of the finitely many catalysts. Each comparison may carry the remaining factors through unchanged by Lemma~\ref{l:semiring}.

\subsection{Bounds near the price and a boundary condition}

The finite colouring bound supplies a choice of $n$ which does not use a dimension bound. For $b>a\,s_i(G)$ put
\[
          \Delta=\log\frac b{a\,s_i(G)},\qquad M=aN .
\]
Every positive integer $n$ satisfying
\[
                  n\Delta\ge\log L(M^n)
\]
works. For fixed $M$ and $\Delta\downarrow0$ one can take $n=O_M(\Delta^{-1}\log(2/\Delta))$, since $\log L(M^n)\le c_M+2\log(n+1)$. This is a bound for the graph order via Lemma~\ref{l:cat}. It need not bound the dimension of a witnessing strategy.

\begin{proposition}\label{p:boundary}
Suppose \eqref{eq:cat} holds in a finite-dimensional model with $b=a\xf(\ov G)$. If $\xf(\ov C)$ is attained by a finite-dimensional representation, so is $\xf(\ov G)$.
\end{proposition}
\begin{proof}
The complement of the right side of \eqref{eq:cat} is a join of $b$ copies of $\ov C$. A direct sum attains rank $b\xf(\ov C)$. Composing with the comparison by Proposition~\ref{p:mono}, including the trimming step, supplies a representation of the complement on the left with ratio at most this value. Equality follows from \eqref{eq:join} and \eqref{eq:mul}.

View that left complement as $(\ov{aG})\vee\ov C$. If its minimum trace is $t$, the span in each $\ov C$ fibre has trace at least $t\xf(\ov C)=1/\xf(\ov{aG})$. The spans therefore attain the minimum cost for $\ov{aG}$. In its decomposition as a join of $a$ copies of $\ov G$, the supports of the copies are orthogonal, each of trace at least $1/a$. All have trace exactly $1/a$. Restrict to any such corner to attain $\xf(\ov G)$.
\end{proof}

This proposition explains one limitation of the mixed-power construction. It does not turn approximation into attainment at the endpoint. If a finite colouring of $\ov{aG}$ by $b$ colours already exists, the trivial catalyst $K_1$ suffices. The general boundary question is separate.

\section[Packing profiles]{Packing profiles and dual inequalities}\label{sec:corner}

For the next several sections choose one of the two tracial settings. Let $\calP(G)$ be the Euclidean closure of the vectors of traces of packings in that setting. Unless explicitly specified, all statements in this section hold for either choice. We call the coordinates of such a vector a profile. Different coordinates of a single profile are always obtained together, possibly by approximation.

\subsection{The corner}

A convex corner in $\R^V_+$ is a compact convex set containing a strictly positive vector and closed under coordinatewise decrease within the orthant. For a corner $K$ its antiblocker is
\[
        \ab K=\{y\in\R^V_+:\langle x,y\rangle\le1
                                      \text{ for every }x\in K\}.
\]
This is another convex corner. The packing corner lies between the probability simplex with its downward closure and the unit cube.

\begin{lemma}\label{l:corner}
The set $\calP(G)$ is a convex corner. Its projection to coordinates indexed by $S\subseteq V(G)$ is $\calP(G|_S)$, and extension by zero realizes the reverse inclusion. Moreover
\[
 \frac1{\xi(G)}=\max_{x\in\calP(G)}\min_v x_v,\qquad
 p_{\mathsf m}(G)=\max_{x\in\calP(G)}\sum_v x_v.
\]
\end{lemma}
\begin{proof}
The unit cube bound is immediate and the individual coordinate unit vectors are realized. Direct sums as in the join calculation give convexity after closure. For downward closure one may delete any subset of projections. The convex hull of all vectors obtained by deleting coordinates of a fixed vector is its entire lower box. This works for arbitrary traces, including atoms. Pass to the closure, or perform the deletions on each approximating family. Restriction and extension by zero preserve all edge constraints. Finally the minimum and the sum are continuous, so optimization over the closure gives the stated extrema.
\end{proof}

The proof of downward closure avoids choosing subprojections of a specified trace in an atomic algebra. In particular no diffuseness is implicit in the use of this corner.

\begin{lemma}[Dual gauge]\label{l:gauge}
For $w\in\R^V_+$ put $\gamma_K(w)=\inf\{s>0:w\in sK\}$. Then
\[
           \gamma_K(w)=\max_{y\in\ab K}\langle y,w\rangle .
\]
In particular $\ab(\ab K)=K$ and
\begin{equation}\label{eq:dualrank}
           \xi(G)=\max_{y\in\ab\calP(G)}\sum_v y_v.
\end{equation}
\end{lemma}
\begin{proof}
The inequality from right to left holds by definition. If $w\notin sK$ for $s>0$, strict separation gives a linear functional larger at $w$ than its supremum on $sK$. Replacing negative coefficients by zero preserves that supremum by downward closure and cannot decrease the value at $w$. The new functional has positive supremum on $K$ because $K$ has a positive point. Divide by that supremum. We obtain a vector in $\ab K$ with value greater than $s$ at $w$. Let $s$ increase to the gauge. The zero case is immediate, and compactness gives the maximum. Taking sublevel sets gives the double antiblocker identity. Use Lemma~\ref{l:corner} with $w=\one$ to conclude.
\end{proof}

\subsection{A substitution identity}

The next formula also applies to fibres of different orders. Denote the gauge of $\calP(G)$ by $\gamma_G$. For a vector $w$ on a substitution let $w_v$ be its restriction to fibre $v$.

\begin{theorem}\label{t:sub}
For $F=G[H_v:v\in V(G)]$ and $w\ge0$,
\begin{equation}\label{eq:sub}
             \gamma_F(w)=\gamma_G\big((\gamma_{H_v}(w_v))_v\big).
\end{equation}
Equivalently $\calP(F)$ is the set of vectors with entries $x_v z_{va}$ for $x\in\calP(G)$ and $z_v\in\calP(H_v)$.
\end{theorem}
\begin{proof}
For a represented profile on $F$ take the span projections over the fibres. They pack $G$. Take $x_v$ to be the trace of this span and $z_v$ to be the profile measured in that corner, choosing the zero vector when the span vanishes. This gives the product description for the represented profile. The set of all displayed products is compact by continuity on a finite product of compact sets. Thus it contains the closure.

Conversely take packing projections realizing the outer and inner profiles. Use one tensor factor for the outer packing and one for each vertex's inner packing. At $(v,a)$ use the outer projection at $v$ times the inner one at $a$ in slot $v$, with other slots left alone. This is a packing because either the outer or the common inner slot witnesses any edge. Approximate arbitrary profiles to conclude.

Now $w\in\calP(F)$ exactly when the vector of inner gauges belongs to $\calP(G)$. In one direction use downward closure. In the converse divide each nonzero fibre by its gauge and use attainment in the closed corner. Both sides of \eqref{eq:sub} are homogeneous, so the matching unit balls imply the identity.
\end{proof}

In particular a clique of $m_v$ clones at $v$ converts an integral demand $m$ into ordinary rank $\gamma_G(m)$, since $\calP(K_j)$ is the downward closed probability simplex on $j$ coordinates. Zero demands can be deleted. Independent clones instead repeat the coordinate, as used below.

\subsection{Products of supporting vectors}

\begin{lemma}\label{l:tensor}
Let $F=G\vee H$ or $G[H]$. Then
\begin{align*}
 x\in\calP(G),\ z\in\calP(H)&\implies x\otimes z\in\calP(F),\\
 y\in\ab\calP(G),\ w\in\ab\calP(H)&\implies
                     y\otimes w\in\ab\calP(F).
\end{align*}
For nonnegative vectors $a,b$ one has
\[
                    \gamma_F(a\otimes b)=\gamma_G(a)\gamma_H(b).
\]
\end{lemma}
\begin{proof}
Tensoring packings gives the first claim even for the OR product. For the second take a profile of the lexicographic product in the form $x_v z_{vu}$ of Theorem~\ref{t:sub}. Then
\[
 \sum_{v,u}y_v w_u x_v z_{vu}
   =\sum_v y_v x_v\langle w,z_v\rangle\le\sum_v y_v x_v\le1.
\]
Every OR profile is a lexicographic profile. The tensor profile gives the upper gauge bound by homogeneity. Tensor maximizing dual vectors from Lemma~\ref{l:gauge} for the lower bound.
\end{proof}

\begin{remark}
The two inclusions are both needed. The first alone gives a way to construct a packing on every product. The second tests \emph{arbitrary} product-graph packings, even those which admit no factorization by coordinates.
\end{remark}

\subsection{A complement inclusion}

For projections $P_v$ packing $G$ and $Q_v$ packing $\ov G$, the projections $P_v\otimes Q_v$ are mutually orthogonal. Thus
\begin{equation}\label{eq:antib}
             \calP(\ov G)\subseteq\ab\calP(G).
\end{equation}
In particular $p_{\mathsf m}(\ov G)\le \xi(G)$. In Section~\ref{sec:entropy} we use the same inclusion to compare entropy functions. Equality of the two corners is a stronger assertion than equality at one choice of weights.

\section[Auxiliary graphs]{Strong products at a packing price}\label{sec:price}

This section proves the second part of Theorem~\ref{t:aux}. The proof works in either tracial setting, with $p_{\mathsf m}$ and $\xi$ chosen consistently. To distinguish the two graphs write $H$ for the auxiliary graph. It will be finite even if the optimum on the right of \eqref{eq:dualrank} uses an irrational vector.

\subsection{An inequality with arbitrary weights}

\begin{lemma}\label{l:project}
If $x\in\calP(\ov G)$ and $z\in\calP(G\bx H)$, then
\[
                    \left(\sum_v x_v z_{vu}\right)_{u\in V(H)}
                     \in\calP(H).
\]
\end{lemma}
\begin{proof}
For actual representing projections $P_v,Q_{vu}$ put
\[
                          Z_u=\sum_v P_v\otimes Q_{vu}.
\]
Two distinct indices $v,w$ are either adjacent in $G$, in which case $Q_{vu}$ and $Q_{wu}$ are orthogonal, or adjacent in $\ov G$, in which case the first factors are orthogonal. Thus $Z_u$ is a projection. For $u\sim u'$ in $H$ the same dichotomy kills terms with distinct indices in $Z_uZ_{u'}$. Equal indices give a zero product in the second factor. The product trace gives the stated coordinates. Passing to the closure finishes the proof.
\end{proof}

Use $x=\one/\xi(\ov G)$ and take the sum of the resulting coordinates. This gives
\begin{equation}\label{eq:upperprice}
              p_{\mathsf m}(G\bx H)\le \xi(\ov G)p_{\mathsf m}(H).
\end{equation}
A weighted version follows by pairing with any nonnegative vector on $H$. The conclusion about profiles is stronger than this particular scalar inequality.

\subsection{Discrete auxiliary graphs}

Choose $y\in\ab\calP(\ov G)$ attaining \eqref{eq:dualrank} for $\ov G$, put $s=\xi(\ov G)$ and $a_v=y_v/s$. Then $\sum a_v=1$, and
\[
                 \max_{x\in\calP(\ov G)}\sum_v a_v x_v=1/s.
\]
The upper bound is dual feasibility and the constant vector with coordinates $1/s$ attains it.

Choose a positive integer $L$. Take integers $m_v\ge0$ with sum $L$ and $|m_v-La_v|\le1$ by rounding down and distributing the remaining units among the nonintegral entries. Construct $H$ on the pairs $(v,j)$ with $1\le j\le m_v$, adjacent precisely when the first coordinates are adjacent in $\ov G$.

\begin{lemma}\label{l:blow}
For this auxiliary graph,
\[
       p_{\mathsf m}(H)=\max_{x\in\calP(\ov G)}\sum_v m_v x_v
         \le L/s+N,\qquad \alpha(G\bx H)\ge L.
\]
\end{lemma}
\begin{proof}
Repeating the projection of $v$ on every copy proves one inequality for the maximum. In any packing of $H$, choose an entry of largest trace in each nonempty part and zero in each empty part. The chosen family packs $\ov G$. Its weighted sum dominates the sum on $H$. This proves the identity, and the upper bound follows from $x_v\le1$ and the rounding errors.

In the product take all $L$ vertices of the form $(v,(v,j))$. Within the same part the auxiliary vertices are distinct and nonadjacent. Across distinct parts, adjacency in $G$ rules out adjacency in $H$ and conversely. In neither case is there a strong edge.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:aux}, price formula]
For $\alpha\le u\le p_{\mathsf m}$, \eqref{eq:upperprice} and Lemma~\ref{l:blow} give at the constructed graph
\[
              s\ge\frac{u(G\bx H)}{p_{\mathsf m}(H)}
              \ge\frac{s}{1+Ns/L}.
\]
Use $s\le N$ and $L=\ceil{2N^2/\delta}$. This even gives a lower bound of $s/(1+\delta/2)$. Let $\delta$ decrease to zero. The matrix case is the claimed theorem.
\end{proof}

\subsection{Exact attainment with rational weights}

\begin{proposition}\label{p:rational}
For $u=\alpha$ the supremum with price $p_{\mathsf m}(H)$ is attained by a finite graph if and only if an optimal probability vector $a$ in the above minimization can be chosen rational.
\end{proposition}
\begin{proof}
Rational weights give equality by clearing denominators, with no rounding error. For the converse take an optimal $H$ and a maximum independent set $I$ in $G\bx H$. Put $I_v=\{u:(v,u)\in I\}$ and $m_v=|I_v|$. We claim
\[
                       \sum_v m_v x_v\le p_{\mathsf m}(H)
                       \quad(x\in\calP(\ov G)).
\]
Indeed the indicator of $I$ belongs to $\calP(G\bx H)$ by a scalar packing. Apply Lemma~\ref{l:project} and sum. Dividing by $|I|=s p_{\mathsf m}(H)$ shows that $a_v=m_v/|I|$ is optimal, by the constant profile lower bound.
\end{proof}

In the tracial setting use $s=\xt(\ov G)$ throughout. Rationality here is required of a \emph{normalized dual vector}. It puts no rationality requirement on the optimum value itself. In particular vertex transitivity gives attainment by taking uniform weights, by averaging a minimizing vector over the automorphisms. In that case one may take $H=\ov G$ and the diagonal independent set. Its size is $N$, and \eqref{eq:upperprice} proves that a larger independent set is impossible.

\begin{corollary}
The function of $G$ in \eqref{eq:price} is multiplicative under strong products, even for a choice of $u$ that is not multiplicative. Furthermore, replacing the right side by
\[
        \sup_{k\ge1,H}
        \left(\frac{u(G^{\bx k}\bx H)}{p(H)}\right)^{1/k}
\]
does not change the value.
\end{corollary}
\begin{proof}
Apply the formula at the product or at each power and use \eqref{eq:mul} on the complements.
\end{proof}

\subsection{Attainment can fail}

\begin{proposition}\label{p:fail}
Let $G=G_1+G_2$ with both summands nonempty and $s_j=\xf(\ov{G_j})$. If $s_1/s_2$ is irrational, no finite $H$ attains the price formula with numerator $\alpha$.
\end{proposition}
\begin{proof}
The total price is $s_1+s_2$ by additivity. Each maximizing $y$ in \eqref{eq:dualrank} for $\ov G$ restricts to a vector in $\ab\calP(\ov{G_j})$, by extension of profiles by zero. Its mass on the $j$th summand is therefore at most $s_j$. Equality of the sum forces both masses. Every optimal probability vector consequently assigns mass $s_1/(s_1+s_2)$ to the first summand. This number is irrational. Apply Proposition~\ref{p:rational}.
\end{proof}

For example, conditional on the existence of any finite graph with irrational projective rank, take its complement and adjoin an isolated vertex. The hypothesis follows in particular from the degree theorem in \cite{Ganz}. The proposition concerns the ordinary numerator. The extraction of a rational vector used an independent set, and need not apply to an arbitrary packing numerator.

\section[Entropy]{Entropy from the packing corner}\label{sec:entropy}

Fix either packing model and write $K=\calP(G)$. For a probability vector $P$ on the vertices define
\begin{equation}\label{eq:h}
 H_K(P)=\min_{x\in K}\sum_{v:P_v>0}P_v\log(1/x_v).
\end{equation}
A positive coefficient at $x_v=0$ costs infinity. Thus coordinates with zero probability can always be removed, by Lemma~\ref{l:corner}. We write $H(P)$ for Shannon entropy in natural units and $D(Q\Vert P)=\sum_{Q_v>0}Q_v\log(Q_v/P_v)$ for relative entropy, infinite if $Q$ charges a zero of $P$.

\subsection{The optimizer and its dual}

\begin{lemma}\label{l:opt}
A minimizer exists and is unique on the support of $P$. For any minimizer $x$, put
\[
     y_v=\begin{cases}P_v/x_v&P_v>0,\\0&P_v=0.\end{cases}
\]
Then $y\in\ab K$ and $\langle y,x\rangle=1$. Conversely these conditions characterize optimality for an $x\in K$ positive on the support. Moreover
\begin{equation}\label{eq:entropydual}
                   H_K(P)+H_{\ab K}(P)=H(P).
\end{equation}
\end{lemma}

\begin{proof}
Compactness and lower semicontinuity give existence, a positive vector gives finiteness, and strict convexity in the supported coordinates gives uniqueness there. Differentiate along the segment from $x$ to any $z\in K$. At the minimum the right derivative
\[
                  -\sum_{v:P_v>0}P_v (z_v-x_v)/x_v
                        =1-\langle y,z\rangle
\]
is nonnegative. This is the claimed dual constraint. The tangent inequality for a convex function gives the converse.

For $z\in K$ and $w\in\ab K$, Jensen's inequality gives
\[
           \sum_{v:P_v>0}P_v\log(z_v w_v/P_v)
                        \le\log\langle z,w\rangle\le0 .
\]
If a product is zero on the support the left side means minus infinity. Equality holds at $x,y$ because $x_v y_v=P_v$. This proves \eqref{eq:entropydual} and optimality of $y$ for the dual problem.
\end{proof}

This proof is the finite-corner entropy argument of \cite{CKLMS}. In particular the optimizer is a point in a compact subset of Euclidean space. It can be used for the estimates even if no packing realizes it exactly.

\begin{proposition}\label{p:maxentropy}
The function $P\mapsto H_K(P)$ is continuous and concave on the simplex, and
\[
             0\le H_K(P)\le\min\{H(P),\log \xi(G)\},
         \qquad \max_P H_K(P)=\log\xi(G).
\]
The maximizing laws are exactly the optimal probability vectors in the auxiliary graph construction applied to $\ov G$.
\end{proposition}
\begin{proof}
For the bounds, $P$ itself belongs to $K$ as does the constant vector of value $1/\xi(G)$. No entry exceeds one. For concavity take the infimum of linear functions from strictly positive profiles. This restriction does not change the value, by mixing an optimizer with the uniform probability vector.

More quantitatively, for $0<\delta<1$ restrict to profiles with all coordinates at least $\delta/N$. The resulting function is Lipschitz with constant $\log(N/\delta)$ in the $\ell^1$ norm. By mixing in weight $\delta$ of the uniform point, the increase in the minimum is at most $-\log(1-\delta)$, uniformly in $P$. This proves continuity also on the boundary.

The constant point is optimal exactly when $\xi(G)P\in\ab K$ by Lemma~\ref{l:opt}. Such laws exist by \eqref{eq:dualrank}, and they are precisely the normalized maximizers there.
\end{proof}

\begin{corollary}[Variance at the maximum]\label{c:zero}
For a law $P$ with $S=\supp P$, the variance of $\log(1/x_v)$ under $P$ vanishes exactly when $H_K(P)=\log\xi(G|_S)$.
\end{corollary}
\begin{proof}
Work on $S$. A constant optimizer with coordinate $a$ satisfies $a\le1/\xi(G|_S)$. Comparing to the largest constant point forces equality. Conversely equality of the entropies makes that point optimal and the optimizing coordinates are unique.
\end{proof}

This criterion uses the graph on the support. A point mass has zero variance even on a graph of large rank.

\subsection{Tensorization and conditioning}

For $F=G\vee H$ or $G[H]$, write $K_F,K_G,K_H$ for the corresponding corners. For laws $P,Q$ use the notation $P\otimes Q$ for the product law.

\begin{proposition}\label{p:tensorH}
For either product
\[
                   H_{K_F}(P\otimes Q)
                     =H_{K_G}(P)+H_{K_H}(Q).
\]
The optimizing profile on the support is the product of the two optimizing profiles. Consequently the variances of their logarithmic costs add.
\end{proposition}
\begin{proof}
Take the two optimal primal and dual pairs from Lemma~\ref{l:opt}. Their tensor products are again feasible by Lemma~\ref{l:tensor} and their coordinatewise products equal $P\otimes Q$. The equality case of \eqref{eq:entropydual} applies. The negative logarithm is a sum of independent random variables.
\end{proof}

For a substitution the profile description gives more. Let $P$ be the law of $(V,A)$ with first marginal $P_V$ and conditional laws $P_{A|v}$ on the fibres. Direct minimization in Theorem~\ref{t:sub} gives
\begin{equation}\label{eq:conditionalH}
 H_{K_F}(P)=H_{K_G}(P_V)
                 +\sum_{v:P_V(v)>0} P_V(v) H_{K_{H_v}}(P_{A|v}).
\end{equation}
Indeed the logarithmic objective separates into one term for the outer profile and one for each conditional profile. For an OR product and a general joint law the right side with all $H_v=H$ is a lower bound. The upper bound given by the sum of marginal entropies follows by using the product of marginal optimizers. This yields, in particular,
\[
 0\le H_{K_G}(P_V)+H_{K_H}(P_A)-H_{K_{G\vee H}}(P)
       \le I(V;A),
\]
where $I(V;A)=H(P_A)-\sum_vP_V(v)H(P_{A|v})$. For the last inequality subtract the conditional lower bound and use \eqref{eq:entropydual} with concavity of the dual entropy. The proof of concavity applies to $\ab K_H$ as it also contains the probability simplex and is contained in the unit cube.

\begin{corollary}
With the model fixed, for any law on $V(G)$,
\[
                H_{\calP(G)}(P)+H_{\calP(\ov G)}(P)\ge H(P).
\]
\end{corollary}
\begin{proof}
Use \eqref{eq:antib} in \eqref{eq:entropydual}. Minimizing over the smaller set increases the minimum.
\end{proof}

\subsection{Two checks on the formula}

For a complete graph the optimizer is $P$ and the cost random variable is ordinary self-information. For an independent graph the all-ones vector works, the entropy is zero and a single colour suffices.

For the disjoint union of cliques $G=\sum_j K_{m_j}$ the corner is the Cartesian product of the downward closed simplexes. The upper inclusion follows from orthogonality within each clique. For the lower inclusion use independent tensor slots for the cliques. Put $p_j=\sum_{v\in K_{m_j}}P_v$. In a clique of positive mass the optimizer on its supported entries is $P_v/p_j$. Thus the cost is $\log(p_j/P_v)$, and the mean is the conditional entropy of the vertex given the clique. Its variance includes both the variance within the cliques and the variance of the conditional entropies across cliques.

For the complement, a complete multipartite graph, the corner is given by $\sum_j\max_{v\in K_{m_j}}x_v\le1$. Necessity follows by choosing a largest projection from each part. Conversely use mutually orthogonal subspaces of the indicated maximum traces and then use downward closure, approximating first by rational traces. The cost is $\log(1/p_j)$ on part $j$. The two costs add pointwise to self-information on the support. These computations give equality in the last corollary for every law, with possibly different dispersions on the two graphs.

\section[Types and subsets]{Exact tests on types and arbitrary subsets}\label{sec:type}

\subsection{A pair of inequalities}

Fix a model $i$ and take the matrix corner for $q,\me,*$ or the tracial corner for $\qc$. Write $K=\calP(G)$. The following elementary estimate gives both a construction and a converse. Let $S$ be a nonempty subset of $V(G)^n$. For a vector $z$ on vertices write $z^n(w)=\prod_{j=1}^n z_{w_j}$ for a word $w$.

\begin{lemma}\label{l:sets}
For $x\in K$, $y\in\ab K$ and $F=G^{\vee n}|_S$,
\begin{equation}\label{eq:sets}
  \sum_{w\in S}y^n(w)
       \ \le\ \xi_i(F)
       \ \le\ \chi_i(F)
       \ \le\ \frac{L(|S|)}{\min_{w\in S}x^n(w)}.
\end{equation}
A zero denominator gives an infinite upper bound. The same inequalities hold with different graphs and profiles in different slots.
\end{lemma}
\begin{proof}
The restriction of a dual vector to $S$ is dual feasible because any primal vector on the induced graph extends by zero. Apply Lemma~\ref{l:tensor} and \eqref{eq:dualrank}. For the other direction the product profile restricts to a feasible profile on $S$. Apply Lemma~\ref{l:corner} and \eqref{eq:sandwich}. The tensor argument does not require identical factors.
\end{proof}

\subsection{Constant composition}

An $n$-type $Q$ has nonnegative coordinates summing to one with each $nQ_v$ integral. Its type class $T_Q$ consists of all words of those letter counts. We use
\begin{equation}\label{eq:type}
       (n+1)^{-N}\le |T_Q|\exp(-nH(Q))\le 1 .
\end{equation}
Indeed the middle expression is the mass of the type under its own product law. It is a largest type mass. To see this, from any count vector of positive probability different from $nQ$, move one count from a surplus letter $u$ to a deficient letter $v$. The ratio of the new mass to the old is $k_u Q_v/((k_v+1)Q_u)\ge1$ for the old counts $k$. Iterating reaches $nQ$. There are at most $(n+1)^N$ types.

\begin{theorem}\label{t:types}
For any $n$-type $Q$ and nonempty $S\subseteq T_Q$, put $\beta=|S|/|T_Q|$. Then
\begin{align*}
 \frac{\beta e^{nH_K(Q)}}{(n+1)^N}
 &\le \xi_i(G^{\vee n}|_S)
 \le \chi_i(G^{\vee n}|_S)\\
 &\le L(|S|) e^{nH_K(Q)}.
\end{align*}
The upper bound for rank itself can omit $L(|S|)$.
\end{theorem}
\begin{proof}
Choose the optimal $x,y$ for $Q$ from Lemma~\ref{l:opt}. Every word in the class satisfies
\[
 x^n(w)=e^{-nH_K(Q)},\qquad
 y^n(w)=e^{nH_K(Q)-nH(Q)}.
\]
Insert these values into Lemma~\ref{l:sets} and use \eqref{eq:type}. For the last statement use the minimum of the primal profile directly.
\end{proof}

Consequently for any sequence of types $Q_n\to P$ and subsets with $\log\beta_n=o(n)$, both logarithmic rates converge to $H_K(P)$. This identifies the type-class refinement of $G\mapsto\xi_i(\ov G)$ at a confusability graph $J$ with $H_{\calP(\ov J)}(P)$. Indeed the complement of $J^{\bx n}|_{T_Q}$ is $(\ov J)^{\vee n}|_{T_Q}$. The error estimates here are finite-length versions for the specified corner in the setting of \cite{Vrana}.

\begin{corollary}[A common upper envelope at fixed composition]
For any spectral point $\phi$ of comparison $i$ and types $Q_n\to P$ on $J$,
\[
 \limsup_n\frac1n\log \phi(J^{\bx n}|_{T_{Q_n}})
       \le H_{\calP(\ov J)}(P).
\]
The greatest point attains equality with a limit for every such sequence.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{t:max} on each individual induced graph and then Theorem~\ref{t:types} with $\beta=1$.
\end{proof}

\subsection{Arbitrary sources}

We now allow any graph $F$, any law $P$ on it and a retained subset $S$. Restrict the alphabet first to $\supp P$. Take an optimizer $x$ and put $J(v)=\log(1/x_v)$. Let $C_i(F,P,\eps)$ be the minimum of $\chi_i(F|_S)$ for $P(S)\ge1-\eps$. The infimum is a minimum because the graph is finite and a classical colouring always exists.

\begin{theorem}[One-shot information bounds]\label{t:info}
For any $S$ with $\chi_i(F|_S)\le M$ and any $\eta>0$,
\begin{equation}\label{eq:info}
 P(S)\le P\{J\le\log M+\eta\}+e^{-\eta}.
\end{equation}
Conversely the set $\{J\le r\}$, when nonempty, is colourable with at most $L(|V(F)|)e^r$ colours.
\end{theorem}
\begin{proof}
By Lemma~\ref{l:opt}, $y_v=P_v e^{J(v)}$ is dual feasible. Therefore
\[
              \sum_{v\in S}P_v e^{J(v)}
                    \le \xi_i(F|_S)\le M .
\]
On the event in $S$ where $J>\log M+\eta$ the exponential factor exceeds $M e^\eta$. This proves the first assertion. For the converse the restricted profile on the level set has minimum at least $e^{-r}$. Apply \eqref{eq:sandwich}.
\end{proof}

Writing $q_P(t)=\inf\{r:P(J\le r)\ge t\}$ for $0<t<1$, we obtain for $0<e^{-\eta}<1-\eps$
\begin{align}
 q_P(1-\eps-e^{-\eta})-\eta
    &\le \log C_i(F,P,\eps)\notag\\
    &\le q_P(1-\eps)+\log L(|V(F)|).
 \label{eq:quantile}
\end{align}
There is no continuity assumption on the distribution function, including at the quantile. The lower bound tests every possible set, not just a union of types. This will be useful even when the law of the logarithmic cost is concentrated at a single value.

\section[Fluctuations]{Fluctuations of the colouring cost}\label{sec:fluct}

\subsection{Independent sources}

For a fixed law $P$ on $G$, choose the same optimal profile at each use. Let $X_1,X_2,\ldots$ be independent letters of law $P$. By Proposition~\ref{p:tensorH} the logarithmic cost for the product is
\[
           J_n=\sum_{j=1}^n J(X_j),\qquad J(v)=\log(1/x_v).
\]
Write $h=H_K(P)$ and $V=\op{Var}_P J$. All moments are finite, since $x$ is positive on the finite support. In this notation $M_i(n,\eps)$ in Theorem~\ref{t:source} equals $C_i(G^{\vee n},P^{\otimes n},\eps)$.

\begin{proof}[Proof of Theorem~\ref{t:source}]
If $V>0$, the Berry--Esseen inequality \cite{Berry,Esseen} gives a constant $B$ with
\begin{equation}\label{eq:be}
 \sup_t\left|\Prob\left\{
       \frac{J_n-nh}{\sqrt{nV}}\le t\right\}-\Phi(t)\right|
             \le \frac B{\sqrt n}.
\end{equation}
Take $\eta=\log n$ in \eqref{eq:quantile} for sufficiently large $n$. Let $z=\Phi^{-1}(1-\eps)$. Since the normal density has a positive minimum on $[z-1,z+1]$, there is a fixed $A$ such that the standard normal probabilities at $z\pm A/\sqrt n$ differ from $1-\eps$ in the respective directions by more than $(B+1)/\sqrt n$ for large $n$. Thus both quantiles appearing in \eqref{eq:quantile} lie between
\[
                  nh+\sqrt{nV}(z-A/\sqrt n)
       \quad\text{and}\quad nh+\sqrt{nV}(z+A/\sqrt n).
\]
The correction terms $\log n$ and $\log L(N^n)$ are $O_G(\log(2n))$.

If $V=0$, $J_n=nh$ on the support. Directly from the estimate in the proof of Theorem~\ref{t:info} and from its upper construction we have
\[
             (1-\eps)e^{nh}\le M_i(n,\eps)
                       \le L(N^n)e^{nh}.
\]
This also proves the asserted expansion.
\end{proof}

\begin{corollary}[Limiting retained mass]
Let $A_i(n,m)$ be the largest mass of a subset of $G^{\vee n}$ colourable with at most $m$ colours, under the product law. If $V>0$ and $\log m_n=nh+\sqrt n\,b+o(\sqrt n)$, then
\[
                A_i(n,m_n)\longrightarrow \Phi(b/\sqrt V).
\]
\end{corollary}
\begin{proof}
Use $\eta=\log n$ for the converse and the threshold $\log m_n-\log L(N^n)$ for the construction. The two standardized thresholds have the same limit and the error in \eqref{eq:be} vanishes.
\end{proof}

At first order, if $\limsup n^{-1}\log m_n<h$, the largest retained mass tends to zero. If $\liminf n^{-1}\log m_n>h$, it tends to one. In either case the assertion follows from the weak law applied to $J_n$ and the same thresholds. This also covers $V=0$. The retained-set convention makes no assertion about the correlation value of an imperfect nonlocal game.

\subsection{Different laws and graphs in each slot}

One advantage of \eqref{eq:quantile} over a proof using only types is uniformity with respect to the alphabet. We state a version for a triangular array. For each $n$ let the slots have finite graphs $G_{nj}$ and independent letters $X_{nj}$ with laws $P_{nj}$. Use the OR product over the row and the product law. Put
\[
 U_n=\sum_j H_{K_{nj}}(P_{nj}),\qquad
 s_n^2=\sum_j\op{Var} J_{nj}(X_{nj}),\qquad
 D_n=\prod_j |V(G_{nj})|.
\]
Here $J_{nj}$ is the optimal cost for the indicated slot, and the same model is used throughout.

\begin{proposition}\label{p:tri}
Assume $s_n\to\infty$, $\log L(D_n)=o(s_n)$ and, for every $\lambda>0$,
\[
 \frac1{s_n^2}\sum_j
 \E\left[Z_{nj}^2\one_{\{|Z_{nj}|>\lambda s_n\}}\right]\longrightarrow0,
 \qquad Z_{nj}=J_{nj}(X_{nj})-\E J_{nj}(X_{nj}).
\]
For fixed $0<\eps<1$, the logarithm of the minimum colouring cost retaining probability $1-\eps$ is
\[
                  U_n+s_n\Phi^{-1}(1-\eps)+o(s_n).
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{l:tensor} and Lemma~\ref{l:opt} the product of the individual optimizers is optimal on the entire row. The Lindeberg central limit theorem \cite{Bill} gives convergence of the normalized sum of the costs to the standard normal distribution. In \eqref{eq:quantile} take $\eta=\sqrt{s_n}$. The two probability levels tend to the same interior point. By strict increase and continuity of the limiting distribution, both normalized quantiles tend to its quantile there. The two additive errors divided by $s_n$ tend to zero.
\end{proof}

A similar statement without any independence follows whenever the optimizer of the joint corner is known and its cost distribution can be controlled. In that case it is the cost of the full joint optimizer that must be used. Replacing this by a sum of marginal costs is generally unjustified.

\subsection{An example with nonzero dispersion}

Let $G=K_2+K_1$. Give total probability $u\in(0,1)$ to the edge, equally divided between its ends. The optimal profile is $(1/2,1/2,1)$. Thus
\[
                  h=u\log 2,\qquad V=u(1-u)(\log 2)^2.
\]
For any fixed set of $k$ positions occupied by edge letters, the words with precisely those active positions form a clique of size $2^k$. Among the words of this pattern all have equal probability. A palette of size $m$ retains at most a fraction $\min(1,m/2^k)$, even in the assisted model. This is the elementary instance of the weighted converse. On the other hand, retaining every pattern up to a threshold requires a common strategy for many overlapping constraints. Theorem~\ref{t:info} gives one at polynomial overhead relative to $2^k$.

\section[Error exponents]{The exponential rate of the omitted mass}\label{sec:error}

Throughout this section restrict the graph to the support of $P$, so $P_v>0$ for every vertex. For $R\ge0$ define
\[
     e_i(n,R)=1-A_i(n,\floor{e^{nR}}).
\]
Use $-\log 0=+\infty$. Put $h=H_K(P)$ and $h_{\max}=\log\xi_i(G)$. If $P$ is a maximizing law then the open interval in the next result is empty.

\begin{theorem}\label{t:exponent}
For $h<R<h_{\max}$ the limit exists and is given by
\begin{equation}\label{eq:exponent}
 \lim_{n\to\infty}-\frac1n\log e_i(n,R)
    =\min_{Q:H_K(Q)\ge R}D(Q\Vert P).
\end{equation}
It is strictly positive and finite. For $R>h_{\max}$ the entire graph is colourable within the budget at all sufficiently large lengths.
\end{theorem}

\begin{proof}
For an $n$-type $Q$, each word has probability
\[
                  e^{-nH(Q)-nD(Q\Vert P)} .
\]
By \eqref{eq:type} the type mass lies between $(n+1)^{-N}e^{-nD(Q\Vert P)}$ and $e^{-nD(Q\Vert P)}$.

Choose $\delta>0$ with $h<R-\delta$. Retain the entire type class for each $Q$ with $H_K(Q)\le R-\delta$. Use separate palettes for the different classes. In a projective strategy this can be done by tensoring the finitely many strategy spaces and padding unused entries by zeros. The same construction with tracial tensor products works for commuting strategies. For assisted colourings use the projective strategies already sufficient for the upper bound. By Theorem~\ref{t:types} the total number of colours is at most
\[
              (n+1)^N L(N^n)e^{n(R-\delta)},
\]
which fits inside the integer budget for large $n$. The omitted mass is at most
\[
 (n+1)^N\exp\left(-n\min_{Q:H_K(Q)\ge R-\delta}D(Q\Vert P)\right).
\]
As $\delta$ decreases to zero the minima increase to the minimum at $R$ by compactness and continuity. This proves the lower bound on the exponent.

For the reverse bound fix $Q$ with $H_K(Q)>R$ and choose types $Q_n\to Q$ by rounding counts. By Theorem~\ref{t:types} the fraction of the $Q_n$ class retained by any strategy within the budget is at most
\[
              (n+1)^N e^{n(R-H_K(Q_n))}.
\]
This goes to zero exponentially. Since the product law is constant within a class, at least half the class probability must be omitted for large $n$. Taking the upper limit of the exponent gives at most $D(Q\Vert P)$. Finally if $H_K(Q)=R$, mix $Q$ with arbitrarily small positive weight of a maximizing law. Concavity puts the mixture strictly above $R$, and relative entropy is continuous since $P$ has full support. This proves equality between the strict infimum and the closed minimum.

Positivity follows since the compact feasible set excludes $P$ and relative entropy vanishes only there. Finiteness follows by full support. For the last statement apply \eqref{eq:sandwich} to the whole graph power.
\end{proof}

There is no conclusion at $R=h_{\max}$ from this argument. At the endpoint the presence of polynomial overhead, as well as integer rounding, can affect exact coverage.

\subsection{A dual family of moments}

For $\lambda>0$ define
\begin{equation}\label{eq:moment}
   B_K(\lambda,P)=\min_{x\in K}\sum_v P_v x_v^{-\lambda}.
\end{equation}
At zero set $B_K(0,P)=1$. The next proposition makes the variational description of the exponent intrinsic to the same packing corner.

\begin{proposition}\label{p:tilt}
For $\lambda\ge0$,
\begin{equation}\label{eq:vari}
 \log B_K(\lambda,P)
        =\max_Q\{\lambda H_K(Q)-D(Q\Vert P)\}.
\end{equation}
These moments multiply over independent OR factors. For $h<R<h_{\max}$ the value in \eqref{eq:exponent} equals
\[
             \sup_{\lambda\ge0}
                 \{\lambda R-\log B_K(\lambda,P)\}.
\]
\end{proposition}

\begin{proof}
For positive $x\in K$ and any probability vector $Q$, Jensen's inequality gives
\[
  \lambda H_K(Q)-D(Q\Vert P)
       \le\log\sum_v P_v x_v^{-\lambda}.
\]
For $\lambda>0$ take the unique minimizing $x$ in \eqref{eq:moment}, which has positive entries. Put $Q_v=P_v x_v^{-\lambda}/B_K(\lambda,P)$. Differentiation along every feasible segment at $x$ gives
\[
                 \sum_v (Q_v/x_v) z_v\le1\qquad(z\in K).
\]
Thus $x$ is also entropy-optimal for $Q$ and Jensen's inequality is an equality at this choice. The zero case is immediate. For a product, use a product candidate in \eqref{eq:moment} for the upper bound. For the lower bound use the product of the maximizing laws in \eqref{eq:vari}, Proposition~\ref{p:tensorH} and additivity of relative entropy.

For completeness let $f(r)=\min_{Q:H_K(Q)\ge r}D(Q\Vert P)$ for $r\le h_{\max}$. This is nondecreasing and convex, by mixing feasible distributions and using concavity of entropy and convexity of divergence. At an interior point $R$ it admits a supporting line with slope $\lambda\ge0$. For every $Q$,
\[
 D(Q\Vert P)\ge f(H_K(Q))\ge f(R)+\lambda(H_K(Q)-R).
\]
By \eqref{eq:vari} this gives $\lambda R-\log B_K(\lambda,P)\ge f(R)$. The other direction for every nonnegative slope follows by substituting a minimizing law for $f(R)$ into \eqref{eq:vari}.
\end{proof}

\begin{example}
For the disjoint edge and isolated vertex with masses as above, the moment is $1-u+u\,2^\lambda$. Symmetry and convexity force equal weights on the edge. If $u\log 2<R<\log 2$, the exponent is
\[
      a\log(a/u)+(1-a)\log((1-a)/(1-u)),\qquad a=R/\log 2 .
\]
Indeed the derivative of the log moment equals $R$ at the tilt with edge mass $a$. Thus both the central limit scale and the upper large-deviation scale reduce in this case to the number of active letters.
\end{example}

\section[Many messages]{Turning packing profiles into messages}\label{sec:codes}

The colouring estimate used a single first success per vertex. For transmission we need a different completion. A vertex of high packing trace will carry many messages, and we also have to prevent confusion between two messages using the same vertex.

\subsection{Disjoint copies and adjacent clones}

Use $\alpha_q(G)=\max\{m:K_m\to_q\ov G\}$. Thus a message $i$ has a projective row $(E_{iv})_v$, and
\[
           E_{iv}E_{jw}=0\quad (i\ne j,\ v\simeq w).
\]
Summing each column gives a projection $P_v$. Along an edge, terms from distinct rows vanish by the displayed condition and terms from the same row by row orthogonality. Thus the column sums pack the graph. Their traces sum to $m$. We have proved
\begin{equation}\label{eq:codeupper}
          \alpha(G)\le\alpha_q(G)\le p(G).
\end{equation}
Taking limits of these integers on powers is the projective convention of \cite{LZ}. The column-sum argument has no counterpart here that would justify replacing the projections by arbitrary positive operators with row sum $\rho$.

Two elementary graph operations will be useful. In $tG$ a vertex $v$ has one instance in each of $t$ disjoint copies. In $G[K_t]$ it has $t$ mutually adjacent clones and every edge of $G$ becomes a complete bipartite graph. We will use one array to code the first graph and colour the second.

\begin{theorem}\label{t:effective}
For $0<\eps\le1/8$ and $t\ge16 N^5\eps^{-5}$,
\begin{align}
   (1-4\eps)p(G)&\le\alpha_q(tG)/t\le p(G),\label{eq:eff1}\\
   \xf(G)&\le\chi_q(G[K_t])/t\le(1+10\eps)\xf(G).
   \label{eq:eff2}
\end{align}
\end{theorem}

For the upper bound in \eqref{eq:eff1}, use $p(tG)=t p(G)$ by restriction to the copies and repetition of a packing. For the lower bound in \eqref{eq:eff2}, apply Lemma~\ref{l:products} with $\xf(K_t)=t$. We prove the other two bounds together.

\subsection{Rows indexed by the successive successes}

Take a packing $P_v$ in dimension $d$, of normalized ranks $p_v$. For a positive integer $\ell$ write $[\ell]=\{1,\ldots,\ell\}$. In $\ell$ tensor copies form
\begin{equation}\label{eq:bern}
 D_{vS}=\prod_{j\in S}P_{vj}
                   \prod_{j\in[\ell]\setminus S}(I-P_{vj}),
             \qquad S\subseteq[\ell].
\end{equation}
These are orthogonal projections summing to the identity at each $v$. Their normalized ranks are the probabilities of the subsets of successes in independent Bernoulli trials with parameter $p_v$. This is a separate distribution at each vertex. No joint distribution across vertices is needed.

Set
\begin{gather*}
 \delta=\eps/N,\quad B=\ceil{1/\delta},\quad
 \ell=\ceil{BN/\delta^2},\\
 k_v=\max(0,\floor{\ell(p_v-\delta)}),\qquad R=\sum_v k_v.
\end{gather*}
For each $1\le i\le k_v$ gather the terms of \eqref{eq:bern} by the position of the $i$th success. Write $A_{vij}$ for the sum where it occurs at $j$ and $D'_{vi}$ for the sum with $|S|<i$. Then
\begin{equation}\label{eq:isuccess}
             \sum_{j=1}^\ell A_{vij}+D'_{vi}=I .
\end{equation}
Each $A_{vij}\le P_{vj}$. At fixed $v,j$ different $i$ give orthogonal projections, since in one subset the same position cannot represent different successive successes. For $v\sim w$, entries $A_{vij}$ and $A_{wi'j}$ are orthogonal for all $i,i'$.

At vertex $v$ the residuals $D'_{vi}$ are nested in increasing order of $i$. If $k_v>0$, the largest has trace at most $1/(4\ell\delta^2)$ by the variance bound $\ell p_v(1-p_v)\le\ell/4$ and Chebyshev's inequality. If $k_v=0$ the vertex uses no row. Thus the combined residual span has relative dimension at most
\[
                   N/(4\ell\delta^2)\le 1/B .
\]
Only one residual per vertex enters this estimate even though there may be many messages there.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.12cm,y=.82cm,font=\small]
\foreach \j in {1,...,8}{
 \draw[ink!55] (\j,0) rectangle +(.82,.82);
 \node[above,ink] at (\j+.41,.83) {\j};
}
\foreach \j in {2,3,6,8}{
 \fill[sea!26] (\j+.02,.02) rectangle +(.78,.78);
 \node[sea] at (\j+.41,.41) {$1$};}
\foreach \j in {1,4,5,7}{\node at (\j+.41,.41) {$0$};}
\foreach \j/\k in {2/1,3/2,6/3,8/4}{
 \draw[->,sea] (\j+.41,0)--+ (0,-.54);
 \node[below] at (\j+.41,-.56) {$i=\k$};}
\node[anchor=east] at (.86,.41) {$S$};
\end{tikzpicture}
\caption{In this term of the measurement, rows one through four select separate positions. A fifth row would use its residual symbol. Grouping is done independently for each fixed vertex.}
\end{figure}

\subsection{Sharing the extra symbols}

Choose $B$ unitaries on the tensor product space sending the combined residual span to pairwise orthogonal subspaces. For batch $b\in[B]$, conjugate \emph{every} entry in \eqref{eq:isuccess} by the same unitary $U_b$. Construct $BR$ rows $(b,v,i)$ with the following $B\ell+R$ symbols:
\[
             (b,j)\quad\text{and}\quad [v,i] .
\]
Brackets designate a symbol of the second kind. Row $(b,v,i)$ has $U_b A_{vij}U_b^*$ at $(b,j)$, and $U_bD'_{vi}U_b^*$ at $[v,i]$. The remaining entries are zero.

\begin{lemma}\label{l:batch}
Let $T=B\ell+R$. Then
\[
                  \alpha_q(TG)\ge BR .
\]
If all $k_v=k>0$, one also has
\[
                  \chi_q(G[K_{Bk}])\le T .
\]
\end{lemma}
\begin{proof}
For the code, message $(b,v,i)$ outputs the vertex $v$ in the copy indexed by the observed symbol. Distinct copies of $G$ cannot be confused. At a symbol $(b,j)$ both rows belong to the same batch. If their vertices are adjacent use $A_{vij}\le P_{vj}$. If the vertices coincide the distinct rows must have different indices $i$, and the fixed-position orthogonality applies. At $[v,i]$ two different rows necessarily have different batches, and their residual spaces are orthogonal.

For the colouring, identify the $Bk$ clones over a vertex with the pairs $(b,i)$. At that clone use its message row and take the symbol as the colour. A conflict requires distinct rows over equal or adjacent vertices at the same symbol. These are exactly the products just checked.
\end{proof}

Using a separate residual symbol for each batch would spend $BR$ extra symbols instead of $R$. The choice of common unitaries avoids this cost. It does not require the residual measurements in different batches to commute with the main entries.

\subsection{Quantitative estimates}

\begin{proof}[Proof of Theorem~\ref{t:effective}]
First note that $1/\ell\le\delta/4$ since $\delta\le1/8$, and
\[
 N/B\le\eps,\quad B\le2/\delta,\quad \ell\le2BN/\delta^2.
\]
In particular $R\le N\ell$ and
\begin{equation}\label{eq:costT}
             T\le(1+\eps)B\ell\le16N^5\eps^{-4}.
\end{equation}

For coding choose $\sum_v p_v\ge p(G)-\eps/4$. Rounding the row counts down gives
\[
 \frac R\ell\ge p(G)-\eps/4-N(\delta+1/\ell)
                    \ge p(G)-3\eps/2.
\]
This is positive since $p(G)\ge1$. Therefore
\[
       \frac{BR}T\ge\frac{1-3\eps/2}{1+\eps}p(G).
\]
Repeat on $\floor{t/T}$ disjoint groups of copies. The same space works for each group because messages in different groups have disjoint, nonconfusable outputs. At most an $\eps$ fraction of the copies are left unused by \eqref{eq:costT}. The resulting factor is at least $1-4\eps$.

For colouring take a common $p_v\ge(1-\eps/4)/\xf(G)$ by approximation and trimming. Then
\[
            k/\ell\ge(1-3\eps/2)/\xf(G)>0
\]
using $\xf(G)\le N$. Lemma~\ref{l:batch} gives
\[
        \frac{T}{Bk}\le\frac{1+\eps}{1-3\eps/2}\xf(G).
\]
Group the clones over each vertex into $\ceil{t/(Bk)}$ groups, padding the last if necessary. Use distinct palettes across groups. Since $Bk\le T\le\eps t$, rounding up increases the bound by a factor at most $1+\eps$. The product $(1+\eps)^2/(1-3\eps/2)$ is at most $1+10\eps$ throughout the specified interval.
\end{proof}

In particular the required number of copies is uniform in the representation dimension. The theorem gives no comparable uniform bound on the space used for the measurements.

\begin{corollary}\label{c:pricecodes}
For every graph $G$,
\[
           \xf(\ov G)
           =\sup_H\lim_{t\to\infty}
                \frac{\alpha_q(t(G\bx H))}{\alpha_q(tH)} .
\]
One can restrict to the independent blowups in Theorem~\ref{t:aux}.
\end{corollary}
\begin{proof}
For each fixed $H$ the two scaled message counts converge to their packing numbers by Theorem~\ref{t:effective}. The denominator limit is at least one. Apply Theorem~\ref{t:aux} with $u=p$.
\end{proof}

\section[Lexicographic powers]{Bounded losses and the strong-product capacity}\label{sec:lex}

\subsection{Converting copies into coordinates}

\begin{lemma}\label{l:lex}
For two nonempty graphs $A,H$ one has
\begin{align}
 \alpha_q(A[H])&\ge\alpha_q(\alpha_q(A)H),\label{eq:lexcode}\\
 \chi_q(H[A])&\le\chi_q(H[K_{\chi_q(A)}]).\label{eq:lexcolor}
\end{align}
\end{lemma}
\begin{proof}
Take a code $F_{i,(j,v)}$ for the disjoint copies of $H$ and a code $Q_{ja}$ with messages $j$ on $A$. At output $(a,v)$ use
\[
                   \sum_j F_{i,(j,v)}\otimes Q_{ja}.
\]
Terms within an entry are orthogonal and the row sum is the identity. For two distinct messages at confusable outputs $(a,v),(a',v')$, the indices $a,a'$ are equal or adjacent. Terms with different $j$ vanish by the $Q$ code. With equal $j$ but distinct $a,a'$ use row orthogonality in $Q$. With equal $j,a$ one has $v\simeq v'$ and the product vanishes by the $F$ code.

For colouring take a colouring $D_{aj}$ of $A$ and a colouring $C_{(v,j),c}$ of the clique substitution. At input $(v,a)$ use the entries
\[
                   \sum_j D_{aj}\otimes C_{(v,j),c}.
\]
They are projections summing to the identity. For adjacent $v,v'$ all products at a common colour vanish by $C$. If $v=v'$ and $a\sim a'$, equal $j$ terms vanish by $D$, and different $j$ terms by the clique in the fibre of $C$.
\end{proof}

These inequalities use opposite positions of $A$. For a power of one fixed graph, associativity permits either grouping while preserving the coordinate order.

\subsection{Summing losses across scales}

For a lexicographic power set
\[
           u_n=\frac{\alpha_q(G^{[n]})}{p(G)^n},
         \qquad v_n=\frac{\chi_q(G^{[n]})}{\xf(G)^n}.
\]
By Lemma~\ref{l:products}, \eqref{eq:codeupper} and the colouring lower bound, $u_n\le1$ and $v_n\ge1$.

\begin{proof}[Proof of the lexicographic assertions in Theorem~\ref{t:codes}]
For complete $G$ the coding assertion holds with equality. Otherwise a pair of nonadjacent vertices gives $\alpha_q(G^{[s]})\ge2^s$. For edgeless $G$ the colouring assertion holds with equality. Otherwise a clique of size two gives $\chi_q(G^{[s]})\ge2^s$. Apply the following argument separately to the nontrivial cases.

Put $\eps_r=2^{-r-4}$ for positive integers $r$ and choose an integer $C\ge1$ with $2^C\ge 2^{29}N^5$. For $s\ge Cr$ we have
\[
            2^s\ge 16 (N^r)^5\eps_r^{-5}.
\]
Use $A=G^{[s]}$ and $H=G^{[r]}$ in Lemma~\ref{l:lex}. The large number of copies required by Theorem~\ref{t:effective} is furnished by the longer block. Thus
\[
             u_{r+s}\ge(1-4\eps_r)u_s,\qquad
             v_{r+s}\le(1+10\eps_r)v_s.
\]

Given $n\ge C+1$, set $r=\floor{n/(C+1)}$ and $s=n-r$. Then $s\ge Cr$. Recurse on $s$ until the remaining exponent $m$ lies between $1$ and $C$. Each positive $r$ is used at most $C+1$ times because the current exponent decreases strictly. Hence the sum of all $\eps_r$ used is at most $(C+1)/16$. The elementary inequalities $\log(1-4x)\ge-8x$ for $0\le x\le1/8$ and $\log(1+10x)\le10x$ show that one may take
\[
            a_N=N^{-C}e^{-(C+1)/2},\qquad
            b_N=N^C e^{5(C+1)/8}.
\]
Here we used $u_m\ge N^{-C}$ and $v_m\le N^C$ at the terminal exponent. These loose constants also include the trivial cases.
\end{proof}

\subsection{Strong products}

For $n\ge1$ write $c_n=\alpha_q(G^{\bx n})$. Tensoring codes gives $c_{m+n}\ge c_m c_n$. For distinct combined messages at least one coordinate message differs and its two corresponding outputs are confusable whenever the product outputs are. Thus
\[
               \Theta_q(G)=\lim_{n\to\infty} c_n^{1/n}
                             =\sup_n c_n^{1/n}
\]
by the superadditive lemma for logarithms. The same reasoning applies to packing numbers by tensoring packing projections and using an adjacent coordinate on each strong edge.

\begin{proof}[Completion of Theorem~\ref{t:codes}]
The disjoint-copy limit was proved in Theorem~\ref{t:effective}. The strong power is a spanning subgraph of the lexicographic power. The first unequal coordinate in a strong edge must be adjacent. Therefore every lexicographic code is also a strong-power code and
\[
             \alpha_q(G^{\bx n})\ge a_N p(G)^n.
\]
Taking roots gives $\Theta_q(G)\ge p(G)$. Apply this to $G^{\bx k}$ and use $\Theta_q(G^{\bx k})=\Theta_q(G)^k$ by the subsequence of multiples of $k$. This proves $\Theta_q(G)\ge p(G^{\bx k})^{1/k}$ for every $k$. The reverse inequality for the limit follows from \eqref{eq:codeupper}.
\end{proof}

The proof does not identify $\Theta_q(G)$ with $p(G)$ without regularization. It also does not identify $\Theta_q$ with capacity when arbitrary encodings assisted by an entangled state are permitted. The projection hypothesis was used twice, for the column sums and in the composition of the two codes.

\subsection{A rationality criterion for the coding numerator}

Theorem~\ref{t:aux} and \eqref{eq:codeupper} give the same price formula with $u=\alpha_q$. The two discrete numerators even have identical finite-attainment behaviour.

\begin{corollary}\label{c:qrat}
For a given graph $G$ the supremum over finite auxiliary graphs is attained for $u=\alpha_q$ if and only if it is attained for $u=\alpha$.
\end{corollary}
\begin{proof}
The classical-to-quantum implication is immediate by the equality of the suprema. Conversely suppose $\alpha_q(G\bx H)=s p(H)$ for $s=\xf(\ov G)$. Take the column-sum packing of a maximum code and denote its profile by $z$. Its entries are rational, being ratios of integer dimensions. Set $m_v=\sum_u z_{vu}$. For every profile $x\in\calP(\ov G)$, Lemma~\ref{l:project} gives $\sum_v x_v m_v\le p(H)$. Since $\sum_v m_v=s p(H)$, normalizing the $m_v$ gives an optimal rational probability vector. Apply Proposition~\ref{p:rational}.
\end{proof}

There is no assertion that a particular quantum-optimal auxiliary graph works classically. The proof clears denominators of a profile of a particular strategy and can change the graph size.

\section[Dimension and effectivity]{Dimension bounds and effectivity}\label{dimension}

The preceding theorems are about infima, suprema and integer optima. Their proofs allow dimensions to depend on the required precision. We record exactly how this dependence enters. The last two applications use additional preprint results, which we isolate explicitly.

\subsection{A dimension restriction that survives taking corners}

Let $\xi^{(d)}(G)$ be the infimum in the matrix model restricted to dimensions at most $d$, with value infinity for an empty feasible set. When finite this value is attained, because the set of possible dimension-to-rank ratios under the cap is finite. For any fixed $d$ it is computable by deciding finitely many systems of polynomial equations and inequalities over the reals \cite{BPR}. For example Hermitian idempotence, the edge products and the integer trace equalities can be written in real and imaginary parts. We use this decidability only as a mathematical fact.

\begin{lemma}\label{l:cap}
For all positive $d$ and nonempty graphs,
\[
          \xi^{(d)}(G\vee H)\ge
                    \xi^{(d)}(G)\xi^{(d)}(H).
\]
If a $c$-colour assisted strategy for $G^{\vee n}$ has density matrix of rank $k$, then
\begin{equation}\label{eq:cap}
                    \xi^{(kc)}(G)\le c^{1/n}.
\end{equation}
\end{lemma}
\begin{proof}
When a representation in dimension at most $d$ exists for the product, restricting to either graph by fixing the other coordinate proves finiteness for both factors. The span proof of Lemma~\ref{l:products} uses only subspaces of the original representation and hence applies with the same cap on both factors. This proves the inequality also in the empty cases.

Use the coordinate-line representation of $K_c$ in Proposition~\ref{p:mono}. It gives rank at least $k$ at every word in dimension $kc$. Apply the capped inequality repeatedly.
\end{proof}

In particular, the use of a large dimension in Proposition~\ref{p:dimension} cannot in general be avoided just by changing to an assisted protocol. A good protocol in a known dimension also supplies a good capped rank at the original graph.

\subsection{Monotone approximations from opposite sides}

The unrestricted matrix rank is upper semicomputable by increasing the dimension cap starting at $d=N$. In contrast tracial rank is lower semicomputable. Here is a direct proof of the latter fact, in the spirit of the moment hierarchy of Navascu\'es, Pironio and Ac\'in \cite{NPA} and the tracial optimization in \cite{PSS}.

\begin{proposition}\label{p:semi}
For a rational $0<t\le1$, infeasibility of a tracial packing with minimum trace at least $t$ is computably enumerable, uniformly in the graph and $t$. Consequently a graph with $\xf(G)=\xt(G)$ has computable common value.
\end{proposition}
\begin{proof}
Use self-adjoint letters $X_v$. For level $\ell$ assign complex moments $m_w$ to words of length at most $2\ell$, with real and imaginary parts in $[-1,1]$. Impose
\[
 m_\varnothing=1,\qquad m_{w^*}=\ov{m_w},\qquad
 m_{uv}=m_{vu},\qquad m_{X_v}\ge t.
\]
Impose the identities for $X_v^2=X_v$ and $X_vX_w=0$ on edges in all left and right word contexts within the level, and positivity of
\[
                     (m_{u^*v})_{|u|,|v|\le\ell}.
\]
These finite tests are decidable by real closed field theory. Actual traces pass every level by positivity and contractivity of the projections.

If all levels are feasible, compactness of the product of the moment boxes gives a simultaneous solution. Equivalently take a diagonal convergent subsequence, as every condition is closed and involves only finitely many moments. Linear extension gives a positive tracial functional on the unital algebra of words modulo the indicated relations. Indeed every multiple of a relation is killed by the context equalities. For an algebra element $A$ and any generating letter $X$,
\[
          m(A^*A)=m(A^*XA)+m(A^*(1-X)A)
                    \ge m((XA)^*XA).
\]
Thus left multiplication by $X$ is contractive on the GNS quotient and defines a bounded projection in its completion. The tracial vector state yields the required finite von Neumann algebra as in Section~\ref{models}.

Hence some finite level fails for every infeasible $t$. From each such failure obtain the lower bound $1/t$ on $\xt(G)$. Together with the initial bound $1$, these give nondecreasing rational approximations by dovetailing over levels and rational thresholds. Their supremum is $\xt(G)$ by the definition of the trace optimum. When the matrix and tracial values agree, approximating the two sides until the interval is short enough computes that real.
\end{proof}

\subsection{Two conditional applications}

We state the precise external inputs from \cite{Ganz}. A real is presented by rational approximations of error at most $2^{-m}$ on query $m$. A computably enumerable degree is a Turing degree containing a computably enumerable set. In the following two corollaries all projective parameters are complex.

\begin{enumerate}
\item The degree theorem \cite[Theorem 1.1]{Ganz} gives one finite graph realizing any prescribed pair of computably enumerable degrees for $\xf$ and $p$.
\item The dimension theorem \cite[Theorem 1.6]{Ganz} gives a fixed graph on which the least dimension of a representation with ratio at most $\xf(G)+2^{-m}$ eventually exceeds every total computable function of $m$.
\end{enumerate}

The distinction is that noncomputability alone need not exclude a computable dimension bound valid along a sparse subsequence of precisions. Only the second input will be used to exclude such subsequences.

\begin{corollary}[Assuming the degree theorem]
The OR colouring rate in each of the three finite-dimensional models and the lexicographic quantum coding rate can have any prescribed pair of computably enumerable degrees on one graph. If the first degree is noncomputable, then
\[
  \lim_{n\to\infty}
      \left(\frac{\chi_*(G^{\vee n})}{\chi_{\qc}(G^{\vee n})}\right)^{1/n}
                 =\frac{\xf(G)}{\xt(G)}>1.
\]
\end{corollary}
\begin{proof}
Take the graph from the first input. Theorems~\ref{t:max} and \ref{t:codes} identify the specified rates exactly. Equality of the ranks would contradict Proposition~\ref{p:semi}. Both limits are positive, so their quotient gives the displayed limit.
\end{proof}

No comparison of the assisted and commuting strategies at a fixed length is used in this proof. Nor does this argument classify the degrees of ordinary strong-product capacity. The coding assertion here uses lexicographic powers.

\begin{corollary}[Assuming the dimension theorem]\label{c:huge}
There exists a fixed finite graph $G$ with the following property. Fix $C\ge1$ and a total computable function $f\colon\N\to\N$. For all sufficiently large $n$, every entanglement-assisted colouring of $G^{\vee n}$ with at most $C\chi_q(G^{\vee n})$ colours has density rank greater than $f(n)$. This includes strategies within factor $C$ of their own optimum.
\end{corollary}

\begin{proof}
Take the graph from the second input. For any such colouring with $c$ colours and density rank $k$, Lemma~\ref{l:cap} gives
\[
 \xi^{(kc)}(G)\le c^{1/n}
       \le \xf(G)\exp\left(\frac{\log C+\log L(N^n)}n\right)
       \le \xf(G)+\frac H{\sqrt n}
\]
for an integer $H\ge1$ depending on $G,C$. Existence of $H$ follows from $\log L(N^n)=O_G(\log(2n))$. Fix it once. For
\[
              H^2 4^m\le n<H^2 4^{m+1}
\]
the error is at most $2^{-m}$. If $k\le f(n)$, since the trivial colouring uses $N^n$ colours, the required dimension is at most
\[
              \max_{H^2 4^m\le j<H^2 4^{m+1}}
                                   f(j)\ceil C N^j .
\]
This is a computable function of $m$ with the two integers $H,\ceil C$ hardwired. Attainment under the cap gives an actual representation in this dimension or less. The second input excludes this for all sufficiently large $m$, hence for all sufficiently large $n$.
\end{proof}

The proof still works if $C$ is replaced by a fixed polynomial in $n$ bounded below by one. Its logarithm contributes $O(\log(2n))$ in the numerator of the exponent, and an integer-coefficient upper polynomial can replace $\ceil C$ inside the maximum. All these assertions are consequences of the stated dimension input. They are not needed for the unconditional finite inequalities.

\section[Further questions]{Further questions}

\subsection{How much can completion cost?}

Define $b(N)$ as the maximum of $\chi_q(G)/\xf(G)$ over graphs with at most $N$ vertices. We proved $b(N)\le L(N)$. One logarithmic factor comes from making the combined residual small enough and one from the height of a binary tree. A more economical completion might assign different lengths to different branches, as in Proposition~\ref{p:tree}. Can one obtain a bound of order $\log(2N)$ for every graph? A separate issue is whether on every fixed graph the ratio $\chi_q(G^{\vee n})/\xf(G)^n$ stays bounded. The proof for lexicographic powers makes use of freedoms in a fibre which are absent for OR powers.

\subsection{The endpoint for a packing numerator}

For the full packing numerator, attaining the supremum with a finite graph $H$ does not force a finite-dimensional packing to attain $p(G\bx H)$. The rationality test for the other numerators could therefore fail to be necessary. Is every graph's optimum attained by some finite auxiliary graph if the numerator is $p$? More specifically, for $G=G_1+K_1$ with irrational $\xf(\ov{G_1})$, equality of the two addends in the upper price bounds would require the same auxiliary graph to attain the bound on $G_1$. The $K_1$ summand always attains its own bound. Thus Proposition~\ref{p:fail} alone cannot give an obstruction in this model.

\subsection{Source costs beyond independent inputs}

The bound \eqref{eq:quantile} uses only the optimizer for the actual joint law. For sources with memory it would be useful to find a tractable description of this optimizer, or a way to compare its fluctuations to those of a sum of local costs. The distinction between a first-order entropy formula and a fluctuation estimate matters here. An error negligible relative to the length need not be negligible relative to its square root. The results of \cite{TV} provide first-order context for such questions.

\medskip
\noindent\textbf{Disclosure.} AI systems developed the arguments and wrote this manuscript under human direction. The mathematical checks were informal. No independent expert validation or formal verification is claimed.

\end{document}